\documentclass[11pt,reqno]{amsart}
\calclayout
\ifdefined\XeTeXversion\else\usepackage[T1]{fontenc}\fi
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{hyperref.sty}{\usepackage[pdfborder={0 0 0},pdfpagelayout=OneColumn]{hyperref}}{\providecommand{\texorpdfstring}[2]{#1}\providecommand{\href}[2]{#2}\providecommand{\url}[1]{\texttt{#1}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\op}{\mathcal{L}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Q}{\mathcal{Q}}
\newcommand{\cc}{\mathfrak{c}}
\newcommand{\id}{I}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\ran}{ran}
\title[The SHAI property for classical and Bochner spaces]{The SHAI property for classical Banach spaces, operator ideals, and Bochner spaces}

\author{Gang Cai}
\address[G. Cai]{School of Mathematical Sciences, Chongqing Normal University, Chongqing 401331, China}
\email{caigang-aaaa@163.com}

\author[Longfa Sun]{Longfa Sun}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology, School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\author{Bentuo Zheng}
\address[B. Zheng]{School of Mathematical Sciences, Hebei Normal University, Shijiazhuang 050016, China}
\email{bentuo@gmail.com}

\thanks{
This work is supported by the National Natural Science Foundation of China (Grant No. 12571141), the Natural Science Foundation of Chongqing (Grant No. CSTB2026NSCQ-GPX308), and the Fundamental Research Funds for the Central Universities (Grant No. 2025MS178).}

\date{}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\subjclass[2020]{Primary 47L10; Secondary 46E30, 46B28}
\keywords{SHAI property, surjective homomorphism, $L_1$ space, spaces of continuous functions, compact operators, bounded operators, one-sided ideals, Calkin algebra}
\newcommand{\B}{\op}\newcommand{\N}{\mathbb N}\theoremstyle{definition}
\newtheorem{historicalproblem}{Problem}

\begin{document}

\begin{abstract}
A Banach space $E$ has the SHAI property if, for every nonzero Banach space $Y$, each surjective algebra homomorphism from $\op(E)$ onto $\op(Y)$ is injective. We prove this property for $L_1(0,1)$ by showing that surjectivity forces $Y$ to be separable. We establish SHAI for every nonzero norm-closed one-sided ideal of $\op(\ell_2)$, including $\K(\ell_2)$. We also prove that $C(K,X)$ has SHAI whenever $K$ is a nonempty compact metrizable space and $X$ is a nonzero separable Banach space with SHAI. These results answer the questions of Johnson, Phillips and Schechtman on $L_1(0,1)$ and $\K(\ell_2)$ and those of Horv\'ath and Kania on $C([0,1])$ and $C([0,\omega^\omega])$. A criterion for unconditional Schauder decompositions yields SHAI for spaces with a subsymmetric Schauder basis and for $L_p(L_s)$ when $1\le p<\infty$ and $1<s<\infty$. For $1<p<\infty$ and $n\ge1$, the identity on $L_p(\ell_1^n)$ factors through $\ell_p(L_1)$ exactly when $p=2$, in which case the least product of the factor norms is $\sqrt n$. Consequently, $L_p(L_1)$ does not embed as a complemented subspace of $\ell_p(L_1)$, answering the isomorphism question of Ansorena and Bello.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

Let $\op(E)$ denote the algebra of bounded linear operators on a Banach space $E$. Following Horv\'ath \cite[Definition~1.1]{Horvath}, we say that $E$ has the \emph{SHAI property} (\emph{surjective homomorphisms are injective}) if, for every nonzero Banach space $Y$, each surjective algebra homomorphism $\Phi:\op(E)\to\op(Y)$ is injective. Equivalently, no quotient of $\op(E)$ by a nonzero proper ideal is isomorphic as an algebra to the full operator algebra of a nonzero Banach space. We call a surjective algebra homomorphism $\Phi:\op(E)\to\op(Y)$ a \emph{singular full quotient} if $Y\ne\{0\}$ and $\ker\Phi\ne\{0\}$. We work over $\mathbb F=\mathbb R$ or $\mathbb C$ and take algebra homomorphisms to be $\mathbb F$-linear. Surjections onto $\op(Y)$ are automatically continuous by Johnson's theorem \cite[Theorem~5.1.5]{Dales}. The real case follows by complexification as in Section~\ref{sec:preliminaries}.

Horv\'ath proved SHAI for the classical complex sequence spaces $c_0$ and $\ell_p$ ($1\le p\le\infty$) and for Hilbert spaces of arbitrary density \cite[Proposition~1.2, Theorem~1.3 and Remark~2.16]{Horvath}. Horv\'ath and Kania extended the sequence-space results to long sequence spaces \cite[Theorem~A]{HK}. For $L_p(0,1)$, Johnson, Phillips and Schechtman used the unconditional Haar decomposition to prove SHAI for $1<p<\infty$ \cite[Corollary~1.6]{JPS}. The case $p=\infty$ follows from $L_\infty(0,1)\simeq\ell_\infty$ \cite[Theorem~4.3.10]{AK}. At $p=1$ the Haar system is conditional, and Johnson, Phillips and Schechtman asked the following question.

\begin{historicalproblem}\cite[Problem~1.9]{JPS}\label{problem:lone}
Does $L_1(0,1)$ have the SHAI property?
\end{historicalproblem}

For separable $Y$, Horv\'ath and Tarcsay proved that every continuous algebra homomorphism from $\op(L_1(0,1))$ to $\op(Y)$ is either zero or injective \cite[Proposition~3.8]{HT}. Our first theorem shows that a surjection always has a separable target space, giving an affirmative answer to Problem~\ref{problem:lone}.

\begin{theorem}\label{thm:lone-target}
Let $Y\ne\{0\}$ be a real or complex Banach space. If there exists a surjective algebra homomorphism
\[
 \Phi:\op(L_1(0,1))\longrightarrow\op(Y),
\]
then $Y$ is separable.
\end{theorem}

To obtain separability, we consider the images of multiplication operators. Each nonzero cyclic subspace for their action on $Y$ is separable and admits a commuting projection. We identify this projection with the image of multiplication by the indicator of a positive-measure set. Its range is isomorphic to $Y$.

A second endpoint arises for the Schatten classes $C_p$ \cite{AL}. Johnson, Phillips and Schechtman proved SHAI for $1<p<\infty$ and described an extension to the trace class $C_1$. They left open the operator-norm endpoint $C_\infty=\K(\ell_2)$ \cite[p.~12]{JPS}.

\begin{historicalproblem}\cite[discussion following Proposition~2.8]{JPS}\label{problem:compact}
Does the space $\K(\ell_2)$ of compact operators, with the operator norm, have the SHAI property?
\end{historicalproblem}

The compact operators form a closed two-sided ideal of $\op(\ell_2)$. We obtain an affirmative answer for all nonzero norm-closed one-sided ideals, each regarded as a Banach space with the operator norm.

\begin{theorem}\label{thm:ideals}
Let $H$ be a separable infinite-dimensional real or complex Hilbert space. Every nonzero norm-closed subspace $E\subseteq\op(H)$ satisfying either one-sided ideal condition
\[
 \op(H)E\subseteq E \quad\text{(left)}\qquad\text{or}\qquad
 E\op(H)\subseteq E \quad\text{(right)}
\]
has the SHAI property in the operator norm.
\end{theorem}

For such an ideal $E$, SHAI concerns homomorphisms with domain $\op(E)$. In particular, $E=\op(H)$ gives the domain $\op(\op(H))$. The proof uses the following representation theorem for the Calkin algebra $\Q(H)=\op(H)/\K(H)$. Write $\cc=2^{\aleph_0}$.

\begin{theorem}\label{prop:calkin}
Let $H$ be a separable infinite-dimensional Hilbert space and let $Y\ne\{0\}$ be a Banach space. If $\pi:\Q(H)\to\op(Y)$ is a nonzero bounded algebra homomorphism, not necessarily unital, then there are bounded operators
\[
 S:\ell_2(\cc)\longrightarrow Y,\qquad
 R:Y\longrightarrow\ell_2(\cc)
\]
such that $RS=\id_{\ell_2(\cc)}$ and $\max\{\|S\|,\|R\|\}\le\|\pi\|$. In particular, $SR$ projects $Y$ onto $S\ell_2(\cc)$, $\|SR\|\le\|\pi\|^2$, and $|\op(Y)|\ge2^\cc$.
\end{theorem}

For $E=\K(H)$, separability bounds the cardinality of a full quotient by $\cc$ (Lemma~\ref{lem:basic}). A nonzero kernel would give a Calkin representation by Proposition~\ref{prop:annihilation}, and hence at least $2^\cc$ operators on the target by Theorem~\ref{prop:calkin}. For an arbitrary closed one-sided ideal, we count restrictions of lifts to $E\cap\K(H)$.

For spaces of continuous functions, the choice of the compact space matters. For example, $C(\beta\mathbb N)\simeq\ell_\infty$ has SHAI, while $\op(C([0,\omega_1]))$ admits a character over $\mathbb C$ \cite[Example~2.4(3)]{Horvath}. Horv\'ath and Kania asked about the following two metrizable compact spaces.

\begin{historicalproblem}\cite[Question~3.26(i),(ii)]{HK}\label{problem:continuous}
Does $C(K)$ have the SHAI property when $K=[0,1]$ or $K=[0,\omega^\omega]$?
\end{historicalproblem}

Theorem~\ref{thm:vector} answers both parts of Problem~\ref{problem:continuous}. For every nonempty compact metrizable space $K$ and every nonzero separable SHAI space $X$, we prove that $C(K,X)$ has SHAI. On the unit interval we use piecewise linear interpolation and disjoint intervals. Milutin's theorem then covers uncountable compact metrizable spaces. For countable compact spaces, a decomposition over clopen ordinal intervals gives a transfinite induction. The following corollary collects these conclusions. We give its proof at the end of Section~\ref{sec:calkin}.

\begin{corollary}\label{thm:main}
The following Banach spaces have the SHAI property over both $\mathbb R$ and $\mathbb C$:
\begin{enumerate}
\item\label{item:lone} $L_1(0,1)$ with Lebesgue measure.
\item\label{item:compact} $\K(H)$ with the operator norm, where $H$ is a separable infinite-dimensional Hilbert space.
\item\label{item:bounded} $\op(H)$ with the operator norm, where $H$ is a separable infinite-dimensional Hilbert space.
\item\label{item:continuous} $C(K)$ with the supremum norm for every nonempty compact metrizable space $K$.
\end{enumerate}\end{corollary}

To pass from these classical spaces to Bochner spaces we use unconditional Schauder decompositions. Johnson, Phillips and Schechtman obtained a criterion for finite-dimensional blocks satisfying a disjoint lower estimate \cite[Theorem~1.4]{JPS}. Konstantos allowed complemented copies of the whole space in selected coordinate spans under the same lower estimate \cite[Theorem~2.6]{Konstantos}. The following criterion allows infinite-dimensional SHAI blocks and requires no disjoint lower estimate.

\begin{theorem}
\label{criterion-no-lower}
Let $E\ne\{0\}$ satisfy $|\B(E)|\le\cc$ and have a countable
unconditional Schauder decomposition $(E_n)_{n\ge1}$. For $A\subseteq\mathbb N$, let $P_A$ denote the projection onto the blocks indexed by $A$. Suppose every nonzero $E_n$ has SHAI, and
there is an almost disjoint family $(A_\alpha)_{\alpha\in\Gamma}$,
$|\Gamma|=\cc$, such that
\[
 V_\alpha P_{A_\alpha}U_\alpha=I_E
 \qquad(\alpha\in\Gamma)
\]
for suitable bounded operators $U_\alpha,V_\alpha$ on $E$.
Then $E$ has SHAI.
\end{theorem}

Weak compactness of operators from $\ell_\infty$ into the target allows us to sum the images of almost disjoint coordinate projections \cite{RosenthalDisjoint,Kalton1974}. For one-dimensional blocks, Theorem~\ref{criterion-no-lower} gives SHAI for every space with a subsymmetric Schauder basis, removing the finite-cotype hypothesis of \cite[Corollary~1.5]{JPS}.

Write $I=(0,1)$ with Lebesgue measure and $L_p(X)=L_p(I;X)$. If $X$ is separable, UMD and has SHAI, the outer martingale differences give SHAI for $L_p(X)$ when $1<p<\infty$. The inner Haar levels give SHAI for $L_p(L_s)$ throughout $1\le p<\infty$ and $1<s<\infty$. When $p=s=1$ the result follows by Fubini's theorem. At the remaining inner endpoint $s=1$, the sequence space $\ell_p(L_1)$ has SHAI by Corollary~\ref{thm:lp-stability}. An isomorphism with $L_p(L_1)$ would transfer this property by conjugation. This connects the endpoint problem with a question of Ansorena and Bello on the classification of mixed-norm spaces \cite[Theorem~4.4]{ABmixed}.

\begin{historicalproblem}\cite[Question~4.5]{ABmixed}\label{problem:mixed}
For $1<p<\infty$, are $L_p(L_1)$ and $\ell_p(L_1)$ isomorphic?
\end{historicalproblem}

The answer is negative for every $1<p<\infty$. Set $Z_n=L_p(I;\ell_1^n)$ and $W=\ell_p(L_1)$. By Theorem~\ref{nonembed}, $I_{Z_n}$ factors through $W$ if and only if $p=2$. At $p=2$ the minimum of $\|A\|\|B\|$ over $A:W\to Z_n$ and $B:Z_n\to W$ with $AB=I_{Z_n}$ is $\sqrt n$. Since the $Z_n$ are contractively complemented in $L_p(L_1)$, a complemented embedding of $L_p(L_1)$ into $W$ would give such factorizations with a bound independent of $n$. Corollary~\ref{cor:endpoint-zero} also excludes every nonzero bounded representation of $\op(L_p(L_1))$ on $W$. Whether $L_p(L_1)$ has SHAI for $1<p<\infty$ remains open (Problem~\ref{prob:inner-endpoint}).

After the preliminaries in Section~\ref{sec:preliminaries}, we prove the $C(K,X)$ theorem in Subsection~\ref{sec:continuous} (Problem~\ref{problem:continuous}) and the $L_1(0,1)$ theorem in Subsection~\ref{sec:lone} (Problem~\ref{problem:lone}). Section~\ref{sec:calkin} answers Problem~\ref{problem:compact} using representations of the Calkin algebra. Section~\ref{sec:decomposition} proves the decomposition criterion and applies it to direct sums. Section~\ref{sec:fibres} develops its Bochner-space applications and gives further criteria for SHAI. Section~\ref{sec:endpoint} answers Problem~\ref{problem:mixed} and studies the operator algebras associated with the inner $L_1$ endpoint. Section~\ref{sec:open} lists the open questions. Appendix~\ref{sec:cardinal-extension} treats Bernoulli fibres under the generalized continuum hypothesis.

\section{Surjective homomorphisms and multiplication projections}\label{sec:preliminaries}

\subsection{Kernels, target spaces and projections}

We write $\F(X)$ and $\K(X)$ for the finite-rank and compact operators on $X$, respectively, and $\id_X$ for the identity. We also use $\K(X,Z)$ for compact operators from $X$ to $Z$. We use $\op(X,Z)$ for the bounded linear operators from $X$ to $Z$. Inner products are linear in the first variable. For real scalars, conjugation and taking real parts both act as the identity. A projection is a bounded idempotent. We write $X\simeq Z$ for an isomorphism of Banach spaces and $|\Gamma|$ for the cardinality of a set $\Gamma$. All isomorphisms between Banach spaces are bounded and have bounded inverses. Strong operator convergence means norm convergence at each vector.

For real Banach spaces $X,Y$, let $\Phi:\op(X)\to\op(Y)$ be a surjective algebra homomorphism. Its complexification is the surjective homomorphism
\[
 \Phi_{\mathbb C}:\op(X)_{\mathbb C}\longrightarrow\op(Y)_{\mathbb C}.
\]
The target is naturally isomorphic to $\op(Y_{\mathbb C})$ as a complex Banach algebra. Indeed, if $J$ denotes conjugation on $Y_{\mathbb C}$, every complex-linear operator $T$ can be written as $T=T_1+iT_2$, where $T_1=(T+JTJ)/2$ and $T_2=(T-JTJ)/(2i)$. Both $T_1$ and $T_2$ commute with $J$ and are complexifications of bounded real operators. Johnson's theorem makes $\Phi_{\mathbb C}$, and hence $\Phi$, continuous. Every surjective homomorphism considered below is therefore bounded.

We will use two consequences of surjectivity. A nonzero kernel contains every finite-rank operator, and the cardinality of the source bounds the size of the target algebra. Part~(4) shows that a projection onto a copy of the source space has nonzero image.

\begin{lemma}\label{lem:basic}
Let $X,Y$ be nonzero Banach spaces, and let $\Phi:\op(X)\to\op(Y)$ be a surjective algebra homomorphism.
\begin{enumerate}
\item $\Phi(\id_X)=\id_Y$.
\item If $\ker\Phi\ne\{0\}$, then $\F(X)\subseteq\ker\Phi$.
\item If $X$ is separable, then $|\op(Y)|\le\cc$ and $|Y^*|\le\cc$. In particular, $Y$ contains no subspace isomorphic to $\ell_\infty$.
\item Suppose that $U,V\in\op(X)$ satisfy $VU=\id_X$ and $UV=P$, where $P$ is a projection. Then $\Phi(P)\ne0$, and $\Phi(U)$ is an isomorphism from $Y$ onto $\Phi(P)Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
Surjectivity gives $\Phi(\id_X)=\id_Y$. If $0\ne D\in\ker\Phi$, choose $x\in X$ and $g\in X^*$ with $g(Dx)=1$. With $(z\otimes h)u=h(u)z$, we have
\[
 (z\otimes g)D(x\otimes h)=z\otimes h
 \qquad(z\in X,\ h\in X^*),
\]
so $\ker\Phi$ contains every finite-rank operator.

If $X$ is separable, each bounded operator is determined by its values on a countable dense set. Since $|X|=\cc$,
\[
 |\op(Y)|\le |\op(X)|\le\cc^{\aleph_0}=\cc.
\]
For fixed $0\ne y\in Y$, the map $g\mapsto y\otimes g$ injects $Y^*$
into $\op(Y)$, where $(y\otimes g)z=g(z)y$. Thus $|Y^*|\le\cc$.

We show that $|\ell_\infty^*|\ge2^{\cc}$.
Consider the countably infinite set
\[
D=\{(n,H):n\ge1,\ H\subseteq\{0,1\}^n\}.
\]
For each $r\in\{0,1\}^{\mathbb N}$ let
$A_r=\{(n,H):r|_n\in H\}$.
Any prescribed pattern of membership in finitely many distinct $A_r$
is realized for every sufficiently large $n$: their prefixes are then
distinct, and $H$ can be chosen accordingly. Consequently each choice,
for all $r$, of $A_r$ or $D\setminus A_r$ has the finite intersection
property and extends to an ultrafilter on $D$.
The $2^{\cc}$ choices give distinct ultrafilters. Ultrafilter limits on
bounded scalar functions give distinct norm-one linear functionals on
$\ell_\infty(D)$, distinguished by the indicators of the $A_r$.
As $D$ is countably infinite, the claimed lower bound follows.

If $Z\subseteq Y$ were isomorphic to $\ell_\infty$, it would be closed,
and Hahn--Banach would make the restriction map $Y^*\to Z^*$
surjective. Hence $|Y^*|\ge2^{\cc}>\cc$, a contradiction.

Set $u=\Phi(U)$ and $v=\Phi(V)$. Since $vu=\id_Y$ and $uv=\Phi(P)$, we have $uY=\Phi(P)Y$ and $u^{-1}=v|_{\Phi(P)Y}$ on this range.
\end{proof}

Restricting a homomorphism to the operators on the range of a projection gives a way to place that projection in the kernel. Horv\'ath and Kania use the same argument for factorization ideals in \cite[Proposition~3.23]{HK}.
\begin{lemma}\label{lem:corner}
Let $X,Y$ be nonzero Banach spaces, and let $\Phi:\op(X)\to\op(Y)$ be a surjective noninjective algebra homomorphism. If $P\in\op(X)$ is a projection such that $PX$ is nonzero and has the SHAI property, then $\Phi(P)=0$.
\end{lemma}

\begin{proof}
If $p=\Phi(P)\ne0$, restriction gives a surjective homomorphism
\[
 P\op(X)P\longrightarrow p\op(Y)p.
\]
Indeed, if $B=pBp$ and $\Phi(A)=B$, then $\Phi(PAP)=pBp=B$. Restriction to the ranges identifies the corner algebras with $\op(PX)$ and $\op(pY)$. For a nonzero rank-one $T\in\op(PX)$, its extension $TP$ satisfies
\[
 0\ne TP\in P\op(X)P\cap\F(X)\subseteq\ker\Phi
\]
by Lemma~\ref{lem:basic}. This contradicts SHAI for $PX$.
\end{proof}

We recall that a family $(S_\alpha)_{\alpha\in\Gamma}$ of infinite subsets of $\mathbb N$ is \emph{almost disjoint} if $S_\alpha\cap S_\beta$ is finite whenever $\alpha\ne\beta$. There is such a family with $|\Gamma|=\cc$. To see this, identify $\mathbb N$ with the set of finite binary strings. For each infinite binary string, take the set of its finite initial segments. Distinct strings give sets with finite intersection.

The SHAI property is invariant under Banach-space isomorphisms. Indeed, an isomorphism $J:X\to Z$ induces the Banach-algebra isomorphism $A\mapsto JAJ^{-1}$ from $\op(X)$ onto $\op(Z)$.

\subsection{Images of multiplication projections}\label{sec:normality}

A measurable partition of $(0,1)$ gives a family of disjoint projections on the source. In the proof for $L_1$ we need their images to form a countably additive family on $Y$. We obtain this additivity from estimates on finite disjoint families and the cardinality bound of Lemma~\ref{lem:basic}.

\begin{proposition}\label{normal}
Let $X$ be a nonzero separable Banach space, let $1\le p<\infty$, and set
$E=L_p((0,1);X)$ with Lebesgue measure $\mu$. Let
$\Phi:\op(E)\to\op(Y)$ be a surjective algebra homomorphism with $Y\ne\{0\}$.
For each measurable $A$ put $M_Af=\one_Af$ and $e_A=\Phi(M_A)$.
There is a constant $C$ such that, for all finite disjoint families $(A_j)$,
\begin{align}
 \left(\sum_j\|e_{A_j}y\|^p\right)^{1/p}
   &\le C\|y\| \qquad(y\in Y),\label{normal-lower}\\
 \left\|\sum_jy_j\right\|
   &\le C\left(\sum_j\|y_j\|^p\right)^{1/p}
     \qquad(y_j\in e_{A_j}Y).\label{normal-upper}
\end{align}
For every countable measurable partition $(A_n)$ of $(0,1)$,
\begin{equation}\label{normal-eq}
 \sum_ne_{A_n}y=y \qquad(y\in Y)
\end{equation}
with unconditional norm convergence. In particular, $A\mapsto e_A$ is
strongly countably additive and, for each $y\in Y$,
\begin{equation}\label{normal-ac}
 \mu(B_n)\longrightarrow0 \quad\Longrightarrow\quad
 \|e_{B_n}y\|\longrightarrow0 .
\end{equation}
\end{proposition}
\begin{proof}
Put $\gamma=\|\Phi\|$. By the open mapping theorem each $S\in\op(Y)$
has a lift of norm at most $\kappa\|S\|$ for a fixed $\kappa$.
Let $p'$ be the conjugate exponent, including $p'=\infty$ when $p=1$.
For disjoint $A_j$ and $T_j\in\op(E)$, H\"older's inequality and the
disjoint-support identity for the Bochner norm give
\[
 \left\|\sum_j T_jM_{A_j}\right\|\le\|(\|T_j\|)_j\|_{\ell_{p'}},
 \qquad
 \left\|\sum_j M_{A_j}T_j\right\|\le\|(\|T_j\|)_j\|_{\ell_p}.
\]
Lifting transfers both inequalities to $\op(Y)$ with constant
$C=\gamma\kappa$, as in \cite[proof of Theorem~1.4]{JPS}.
Fix a unit vector $y_0\in Y$ and $h\in Y^*$ with $\|h\|=h(y_0)=1$.
For \eqref{normal-lower} apply the first inequality to
$S_jz=a_j h_j(z)y_0$, where $\|h_j\|\le1$ and
$h_j(e_{A_j}y)=\|e_{A_j}y\|$. Evaluate at $y$ and take the supremum
over nonnegative $(a_j)$ in the unit ball of $\ell_{p'}$.
For \eqref{normal-upper} use $S_jz=h(z)y_j$ in the second inequality
and evaluate at $y_0$.

Write $e_n=e_{A_n}$. By \eqref{normal-upper} and \eqref{normal-lower}, for every finite $F\subseteq\{n>N\}$,
\[
 \Big\|\sum_{n\in F}e_ny\Big\|
 \le C\Big(\sum_{n>N}\|e_ny\|^p\Big)^{1/p}\longrightarrow0
 \qquad(N\to\infty).
\]
Thus $Qy=\sum_n e_ny$ converges unconditionally and defines a bounded projection with $Qe_n=e_nQ=e_n$.
Set $R=I_Y-Q$. Finite additivity gives $R=0$ if only finitely many
blocks have positive measure. Otherwise discard null blocks and suppose
$R\ne0$.

Let $E_n=M_{A_n}E$. Normalization and rescaling of the atomless Lebesgue
measure on $A_n$ give an isometry from $E$ onto $E_n$, and
$E=(\bigoplus_nE_n)_{\ell_p}$. Take an almost disjoint family
$(S_\alpha)_{\alpha\in\Gamma}$ of infinite subsets of $\mathbb N$ of
cardinality $\cc$ and write
$S_\alpha=\{s_\alpha(1)<s_\alpha(2)<\cdots\}$.
Blockwise isometries from $E_k$ onto $E_{s_\alpha(k)}$ give an isometric
insertion $U_\alpha$ and its contractive inverse $V_\alpha$ on the
selected blocks, extended by zero on the remaining ones. Thus
\[
 V_\alpha U_\alpha=I_E,\qquad U_\alpha V_\alpha=M_{B_\alpha},
 \qquad B_\alpha=\bigcup_{n\in S_\alpha} A_n .
\]
Put $u_\alpha=\Phi(U_\alpha)$, $v_\alpha=\Phi(V_\alpha)$ and
$r_\alpha=u_\alpha Rv_\alpha$. Since $v_\alpha u_\alpha=I_Y$, each
$r_\alpha$ is a nonzero idempotent of norm at most $K=\gamma^2\|R\|$,
and $r_\alpha=e_{B_\alpha}r_\alpha=r_\alpha e_{B_\alpha}$.
For $n=s_\alpha(k)$ the block identities
$e_nu_\alpha=u_\alpha e_k$ and $v_\alpha e_n=e_kv_\alpha$ give
$e_nr_\alpha=r_\alpha e_n=0$. For $n\notin S_\alpha$ both products
also vanish.

For finite $F\subset\Gamma$, delete from each $S_\alpha$, $\alpha\in F$,
its intersections with the other sets in this family. The corresponding
unions $D_\alpha$ of the remaining blocks are disjoint. Each deletion
is finite, so $r_\alpha=e_{D_\alpha}r_\alpha=r_\alpha e_{D_\alpha}$.
In particular $r_\alpha r_\beta=0$ for distinct indices. By
\eqref{normal-lower},
\[
 \sum_{\alpha\in F}\|r_\alpha y\|^p
 \le K^p\sum_{\alpha\in F}\|e_{D_\alpha}y\|^p
 \le (KC\|y\|)^p .
\]
For each $y$, the nonzero terms are countable and their $p$th powers
are summable. Applying \eqref{normal-upper} to each finite tail, with
its own disjoint sets $D_\alpha$, gives an unconditional strong sum
$R_Jy=\sum_{\alpha\in J}r_\alpha y$ for every $J\subseteq\Gamma$.
The bound $\|R_J\|\le KC^2$ follows from the same estimates.
The $R_J$ are distinct, as their restrictions to $r_\alpha Y$ are
the identity or zero according to whether $\alpha\in J$.
This yields $2^{\cc}$ operators on $Y$, contradicting
Lemma~\ref{lem:basic}(3) since $E$ is separable. Hence $R=0$.

Adjoining the complementary set to a disjoint sequence gives strong
countable additivity. In particular $e_{H_n}y\to0$ whenever $H_n$
decreases to a null set. If \eqref{normal-ac} failed, a subsequence
would satisfy $\sum_n\mu(B_n)<\infty$ with $\|e_{B_n}y\|$ bounded
away from zero. Its tail unions $H_n=\bigcup_{k\ge n}B_k$ decrease to
a null set and $\|e_{B_n}y\|\le\gamma\|e_{H_n}y\|\to0$.
\end{proof}

\section{The SHAI property for \texorpdfstring{$C(K,X)$ and $L_1$}{C(K,X) and L1}}\label{sec:function-spaces}
\subsection{Continuous functions on compact metrizable spaces}\label{sec:continuous}

We use the following criterion for both the unit interval and countable compact spaces. A sequence of approximations to the identity gives rise to an embedding of $\ell_\infty$ in the target of any putative singular full quotient.

\begin{proposition}\label{prop:packing}
Let $E$ be separable and $Q_nx\to x$ for every $x\in E$, where each $Q_n\in\op(E)$ has finite rank or is a projection with nonzero SHAI range. Suppose $J_n,R_n\in\op(E)$ satisfy
\[
 \sup_n\|R_n\|<\infty,\qquad R_nJ_m=\delta_{nm}I_E,\qquad
 \Big\|\sum_{n\in F}J_nx_n\Big\|\le K\max_{n\in F}\|x_n\|
\]
for some $K<\infty$, all nonempty finite $F\subset\mathbb N$, and all $(x_n)_{n\in F}\subset E$. Then $E$ has SHAI.
\end{proposition}
\begin{proof}
For a noninjective surjection $\Phi$ as in Lemma~\ref{lem:basic}, Lemmas~\ref{lem:basic} and~\ref{lem:corner} give $\Phi(Q_n)=0$. Put $T_n=I-Q_n$. For $a\in\ell_\infty$, the preceding estimate and $T_nx\to0$ give
\[
 A_ax=\sum_n a_nJ_nT_nx,\qquad
 \|A_a\|\le K\sup_n\|T_n\|\,\|a\|_\infty,\qquad R_nA_a=a_nT_n,
\]
where $\sup_n\|T_n\|<\infty$ by uniform boundedness. Choose $y\in Y$, $h\in Y^*$ with $\|y\|=\|h\|=h(y)=1$. The bounded maps $Sa=\Phi(A_a)y$ and $Rz=(h(\Phi(R_n)z))_n$ satisfy
\[
 (RSa)_n=h(\Phi(R_nA_a)y)=a_n h(\Phi(T_n)y)=a_n.
\]
Thus $RS=I_{\ell_\infty}$, contradicting Lemma~\ref{lem:basic}(3).
\end{proof}

For the unit interval, interpolation supplies the projections in Proposition~\ref{prop:packing}. For countable compact spaces the corresponding projections arise from clopen partitions.

\begin{theorem}\label{thm:vector}
Let $K$ be a nonempty compact metrizable space and $X$ a nonzero separable Banach space with the SHAI property. Then $C(K,X)$ has the SHAI property over the same scalar field.
\end{theorem}
\begin{proof}
First take $K=[0,1]$ and put $E=C([0,1],X)$. Piecewise-linear interpolation on the grid $0,1/n,\ldots,1$ defines a norm-one projection $Q_n$ on $E$. Uniform continuity gives $Q_nf\to f$ for each $f$. Evaluation at the nodes identifies the range isometrically with the space $\ell_\infty^{\,n+1}(X)$ of $(n+1)$-tuples with the maximum norm. This sum has SHAI by finite-sum permanence \cite[Proposition~1.6]{Horvath}. Indeed, over either scalar field Lemma~\ref{lem:corner} would send every coordinate projection to zero under a noninjective surjection, although their finite sum is the identity. Interpolants with values at the nodes in a fixed countable dense subset of $X$ form a countable dense subset of $E$ when all grids are used.

For $n\ge1$ set
\[
\alpha_n=2^{-n},\quad \delta_n=\tfrac32\,2^{-n},\quad
\beta_n=\alpha_n+\tfrac13(\delta_n-\alpha_n),\quad
\gamma_n=\alpha_n+\tfrac23(\delta_n-\alpha_n).
\]
The closed intervals $I_n=[\alpha_n,\delta_n]$ are pairwise disjoint
and accumulate only at $0$.
Define $J_n:E\to E$ by
\[
(J_nf)(t)=
\begin{cases}
\dfrac{t-\alpha_n}{\beta_n-\alpha_n}f(0),
    &\alpha_n\le t\le\beta_n,\\[4pt]
f\!\left(\dfrac{t-\beta_n}{\gamma_n-\beta_n}\right),
    &\beta_n\le t\le\gamma_n,\\[4pt]
\dfrac{\delta_n-t}{\delta_n-\gamma_n}f(1),
    &\gamma_n\le t\le\delta_n,\\[4pt]
0,&t\notin I_n.
\end{cases}
\]
The formulas agree at their endpoints. Define also
\[
(R_ng)(s)=g\bigl(\beta_n+(\gamma_n-\beta_n)s\bigr),\qquad 0\le s\le1.
\]
Then $J_n,R_n\in\op(E)$, $\|J_n\|=\|R_n\|=1$, and
\begin{equation}\label{eq:continuous-coordinates}
R_nJ_m=\begin{cases}\id_E,&m=n,\\0,&m\ne n.\end{cases}
\end{equation}

Disjoint supports give $\|\sum_{n\in F}J_nx_n\|=\max_{n\in F}\|x_n\|$ for nonempty finite $F$. Proposition~\ref{prop:packing} now gives SHAI for $C([0,1],X)$.

If $K$ is uncountable, Milutin's theorem gives an isomorphism $S:C(K)\to C([0,1])$. Over the complex field one may complexify a real isomorphism. The identifications
\[
 C(K,X)=C(K)\widehat\otimes_\varepsilon X,\qquad
 C([0,1],X)=C([0,1])\widehat\otimes_\varepsilon X
\]
are isometric. Indeed, the injective norm of $\sum_i f_i\otimes x_i$ equals $\sup_{t\in K}\|\sum_i f_i(t)x_i\|$, and partitions of unity give density of such sums. Thus $S\otimes I_X$ extends to an isomorphism between the two vector-valued spaces, with inverse induced by $S^{-1}\otimes I_X$ \cite[p.~29]{KaltonContinuous}. Isomorphism invariance and the interval case give the assertion.

We turn to countable $K$. Write $K_\alpha=[0,\omega^\alpha]$ with the order topology and $E_\alpha=C(K_\alpha,X)$ for each countable ordinal $\alpha$. We prove by transfinite induction that $E_\alpha$ is separable and has SHAI. For $\alpha=0$, the ordinal interval has two points, so $E_0$ is a finite sum of copies of $X$. Suppose $\alpha>0$. If $\alpha=\beta+1$, set $\beta_n=\beta$ for all $n$. If $\alpha$ is a limit ordinal, choose a nondecreasing sequence $(\beta_n)$ cofinal in $\alpha$ with $\beta_n<\alpha$. In both cases the ordinal sum satisfies
\[
 \sum_{n=1}^\infty(\omega^{\beta_n}+1)=\omega^\alpha .
\]
For a successor exponent this follows by summing countably many equal blocks. For a limit exponent all finite partial sums lie below $\omega^\alpha$ and are cofinal in it. Thus $K_\alpha$ is the one-point compactification of disjoint clopen copies of the $K_{\beta_n}$. Subtracting the value at the last point and restricting to the clopen pieces gives
\[
 E_\alpha\simeq X\oplus Z,\qquad
 Z=\Big(\bigoplus_{n=1}^{\infty} E_{\beta_n}\Big)_{c_0}.
\]
Continuity at the last point is equivalent to the norms of these restrictions tending to zero. The inverse map adds back the common endpoint value.

By induction each $E_{\beta_n}$ is separable and has SHAI, so $Z$ is separable. Its initial coordinate projections converge strongly to the identity and have finite sums of SHAI spaces as ranges. For $n\le m$, let $j_{nm}:E_{\beta_n}\to E_{\beta_m}$ extend a function by zero from the clopen initial segment $K_{\beta_n}$, and let $r_{nm}$ restrict it to that segment. These are contractions with $r_{nm}j_{nm}=I$. Partition $\mathbb N$ into infinite sets $A_i=\{m_i(1)<m_i(2)<\cdots\}$. Since $m_i(n)\ge n$, we may define operators on $Z$ by
\[
 (J_i z)_{m_i(n)}=j_{n,m_i(n)}z_n,\qquad
 (J_i z)_k=0\quad(k\notin A_i),\qquad
 (R_i w)_n=r_{n,m_i(n)}w_{m_i(n)} .
\]
Then $\|R_i\|\le1$ and $R_iJ_j=\delta_{ij}I_Z$. Disjoint coordinate supports give $\|\sum_{i\in F}J_i z_i\|=\max_{i\in F}\|z_i\|$ for every nonempty finite $F$. Proposition~\ref{prop:packing} gives SHAI for $Z$. Finite-sum permanence now gives SHAI for $E_\alpha$, which is also separable.

Every infinite countable compact metrizable space is homeomorphic to $[0,\omega^\alpha m]$ for some countable $\alpha>0$ and positive integer $m$ \cite[Theorem~2.5]{AlvarezMerino}. This interval is a disjoint union of $m$ clopen copies of $K_\alpha$. The first is $[0,\omega^\alpha]$ and the others are $(\omega^\alpha j,\omega^\alpha(j+1)]$, $1\le j<m$. Each of the latter is order-isomorphic to $K_\alpha$, since deleting the first point of $[0,\omega^\alpha]$ preserves its order type for $\alpha>0$. Consequently $C(K,X)$ is a finite sum of copies of $E_\alpha$ and has SHAI. A finite $K$ gives a finite sum of copies of $X$ directly.
\end{proof}

\subsection{The Lebesgue space \texorpdfstring{$L_1(0,1)$}{L1(0,1)}}\label{sec:lone}

For the rest of this section, let $\Omega=(0,1)$ with completed Lebesgue measure $\mu$, put $X=L_1(\mu,\mathbb F)$, and fix a surjective homomorphism
\[
 \Phi:\op(X)\longrightarrow\op(Y),\qquad Y\ne\{0\}.
\]
For $f\in L_\infty(\mu)$ and a measurable set $A$, write
\[
 P_A=M_{\one_A},\qquad \rho(f)=\Phi(M_f),\qquad
 p_A=\rho(\one_A),\qquad \gamma=\|\Phi\|.
\]
Sets and functions are identified modulo null sets. By Lemma~\ref{lem:basic},
\[
 p_\Omega=\id_Y,\qquad p_Ap_B=p_{A\cap B},\qquad \|p_A\|\le \gamma.
\]

For every measurable $A$ with $\mu(A)>0$, the space $L_1(A,\mu)$ is linearly isometric to $X$. This follows by normalizing the measure on $A$, using the isomorphism of atomless standard probability spaces, and rescaling functions. Thus there are operators $U_A,V_A\in\op(X)$ satisfying
\begin{equation}\label{eq:fullsupport}
 \|U_A\|=\|V_A\|=1,\qquad
 V_AU_A=\id_X,\qquad U_AV_A=P_A.
\end{equation}
Here $U_A$ is an isometry onto $P_AX$ and $V_A=U_A^{-1}P_A$.

Taking $p=1$ and scalar values in Proposition~\ref{normal} shows that
$A\mapsto p_A$ is strongly countably additive and that
$\mu(B_n)\to0$ implies $\|p_{B_n}y\|\to0$ for each $y$.
Fix the constant $C$ from \eqref{normal-lower}. For every finite
measurable partition $\mathcal P$ we then have
$\sum_{A\in\mathcal P}\|p_Ay\|\le C\|y\|$.

The proof of Theorem~\ref{thm:lone-target} uses these estimates twice.
Strong countable additivity gives a scalar measure for each cyclic
subspace and a projection onto that subspace commuting with all the
multipliers. Absolute continuity controls the images, under $\Phi$, of
the errors in dyadic compressions. This identifies the commutant of
$\rho(L_\infty)$ with $\rho(L_\infty)$ itself. The cyclic projection
is therefore some $p_A$, and \eqref{eq:fullsupport} identifies its
separable range with $Y$.

For $y\in Y$, let
\[
 Z_y=\overline{\{\rho(f)y:f\in L_\infty(\mu)\}}
\]
be the cyclic subspace generated by $y$ under $\rho$.

Countable additivity allows us to realize $Z_y$ as a scalar $L_1$-space. For the subsequent commutant argument we also need a projection onto $Z_y$ that preserves the action of each multiplier.

\begin{lemma}\label{lem:cyclic}
For every $0\ne y\in Y$, the space $Z_y$ is separable and there is a projection $Q_y\in\op(Y)$ such that
\[
 Q_yY=Z_y,\qquad \|Q_y\|\le C,\qquad Q_y\rho(f)=\rho(f)Q_y
 \quad(f\in L_\infty(\mu)).
\]
\end{lemma}

\begin{proof}
We first identify $Z_y$ with an $L_1$-space under an equivalent norm, and then construct a projection onto it. Define
\begin{equation}\label{eq:newnorm}
 N(z)=\sup_{\mathcal P}\sum_{A\in\mathcal P}\|p_Az\|,
 \qquad \|z\|\le N(z)\le C\|z\|,
\end{equation}
where $\mathcal P$ ranges over finite measurable partitions of $\Omega$. If a finite family $(z_j)$ satisfies $z_j=p_{A_j}z_j$ for disjoint sets $A_j$, then
\begin{equation}\label{eq:additivenorm}
 N\left(\sum_jz_j\right)=\sum_jN(z_j).
\end{equation}
The upper bound follows from the triangle inequality. For the reverse bound, choose partitions approaching each $N(z_j)$ and refine them together with the sets $A_j$. Refinement does not decrease the sums in \eqref{eq:newnorm}, and each resulting cell supports at most one $z_j$. This proves \eqref{eq:additivenorm}. In particular, every $p_A$ is contractive for $N$, and
\[
 N(z)=\sum_{A\in\mathcal P}N(p_Az).
\]

Fix $y\ne0$ and put $\lambda(A)=N(p_Ay)$. Equation~\eqref{eq:additivenorm} and Proposition~\ref{normal} show that $\lambda$ is a finite positive countably additive measure with $\lambda\ll\mu$. For a disjoint simple function $f=\sum_ja_j\one_{A_j}$,
\[
 N(\rho(f)y)=\sum_j|a_j|\lambda(A_j)=\|f\|_{L_1(\lambda)}.
\]
Consequently the map $f\mapsto\rho(f)y$ extends to an isometry
\begin{equation}\label{eq:cyclicJ}
 J:L_1(\lambda)\longrightarrow(Y,N).
\end{equation}
Its closed range is $Z_y$, and
\[
 J(\one_Af)=p_AJf\qquad(f\in L_1(\lambda)).
\]
These assertions follow by density of simple functions. Since $\lambda\ll\mu$, dyadic simple functions with coefficients in a fixed countable dense subset of $\mathbb F$ form a countable dense subset of $L_1(\lambda)$. Hence $Z_y$ is separable.

To construct the projection, let $w=d\lambda/d\mu$ and $S=\{w>0\}$. Since $\lambda(S^c)=0$, we have $p_Sy=y$. Choose a norm-one functional $\ell_0$ on $(Y,N)$ such that $\ell_0(y)=N(y)$, and set $\ell=\ell_0p_S$. Then $\|\ell\|_{(Y,N)^*}=1$ and $\ell(y)=N(y)$. For every measurable $A$,
\begin{equation}\label{eq:normfunctional}
 \ell(p_Ay)=\lambda(A).
\end{equation}
Indeed, $y=p_Ay+p_{A^c}y$ and $N(y)=N(p_Ay)+N(p_{A^c}y)$. The inequalities
\[
 \operatorname{Re}\ell(p_Ay)\le|\ell(p_Ay)|\le N(p_Ay)
\]
and their counterparts for $A^c$ must all be equalities. This gives \eqref{eq:normfunctional} as an equality of nonnegative real numbers.

For $z\in Y$, define $\nu_z(A)=\ell(p_Az)$. Strong countable additivity of $p_A$ makes $\nu_z$ a countably additive signed measure when $\mathbb F=\mathbb R$, and a complex measure when $\mathbb F=\mathbb C$. For every finite partition $\mathcal P$,
\[
 \sum_{A\in\mathcal P}|\nu_z(A)|
 \le\sum_{A\in\mathcal P}N(p_Az)=N(z),
\]
so $|\nu_z|(\Omega)\le N(z)$. The choice $\ell=\ell_0p_S$ ensures that $\nu_z\ll\lambda$ for every $z\in Y$. If $\lambda(A)=0$, then $\mu(A\cap S)=0$, and the definition of $\ell$ gives
\[
 \nu_z(A)=\ell_0(p_{A\cap S}z)=0.
\]
The scalar Radon--Nikodym theorem therefore defines a linear operator
\[
 T_y:Y\longrightarrow L_1(\lambda),\qquad
 T_yz=\frac{d\nu_z}{d\lambda},
 \qquad \|T_yz\|_1\le N(z).
\]

Equation~\eqref{eq:normfunctional} gives $T_yJf=f$ for simple $f$, and hence for every $f\in L_1(\lambda)$. Thus $Q_y=JT_y$ is a projection onto $Z_y$, and
\[
 N(Q_yz)=\|T_yz\|_1\le N(z),\qquad \|Q_y\|\le C.
\]
Since
\[
 \nu_{p_Az}(B)=\nu_z(A\cap B),
\]
we have $T_yp_Az=\one_AT_yz$. Together with \eqref{eq:cyclicJ}, this proves $Q_yp_A=p_AQ_y$. Uniform approximation by simple functions gives commutation with every $\rho(f)$.
\end{proof}

We next identify the commutant of $\rho(L_\infty)$ by taking dyadic compressions of a lift of a commuting operator. The following regularity theorem lets us treat
positive operators first. Here positivity means preservation of the
cone of nonnegative real functions.

\begin{lemma}\label{lem:regular}
Every $T\in\op(L_1(\mu,\mathbb R))$ has the form $T=A-B$ with $A,B\ge0$. Every $T\in\op(L_1(\mu,\mathbb C))$ has the form
\[
 T=(A-B)+i(C-D),\qquad A,B,C,D\ge0,
\]
where the positive operators in each representation are bounded on the same $L_1$ space as $T$.
\end{lemma}
\begin{proof}
The real assertion is the Kantorovich--Vulikh regularity theorem
\cite[Theorem~1.1]{AW}, since $L_1(\mu,\mathbb R)$ is an $AL$-space
with a Levi norm. For a complex operator $T$, apply the real assertion
to $f\mapsto\operatorname{Re}(Tf)$ and $f\mapsto\operatorname{Im}(Tf)$
on real inputs. The complex-linear extensions of the four positive
operators are bounded and positive. Their indicated combination agrees
with $T$ on real inputs and hence on all of $L_1(\mu)$.
\end{proof}
For the dyadic partition $\mathcal P_n$ of $\Omega$ at level $n$, put
\[
 D_n(T)=\sum_{A\in\mathcal P_n}P_ATP_A\qquad(T\in\op(X)).
\]
For a uniformly bounded sequence of positive errors $R_n$, control of $R_n\one$ suffices to pass to a strong limit on $Y$. The small-set estimate in Proposition~\ref{normal} supplies the needed control of the images.

\begin{lemma}\label{lem:transfer}
Let $R_n$ be positive operators on $L_1(\mu)$ with $M=\sup_n\|R_n\|<\infty$ and $\|R_n\one\|_1\to0$. Then $\Phi(R_n)y\to0$ for every $y\in Y$.
\end{lemma}
\begin{proof}
Let $g_n=R_n^*\one\in L_\infty(\mu)$. Positivity gives $g_n\ge0$, and
\[
 \int g_n\,d\mu=\int R_n\one\,d\mu=\|R_n\one\|_1\longrightarrow0.
\]
For $\varepsilon>0$, set $B_n=\{g_n>\varepsilon\}$. Then $\mu(B_n)\le\varepsilon^{-1}\|g_n\|_1\to0$, and
\begin{equation}\label{eq:goodset}
 \|R_nP_{B_n^c}\|\le\varepsilon.
\end{equation}
Indeed, a positive operator satisfies $|Af|\le A|f|$. Over $\mathbb R$, this follows from $-|f|\le f\le|f|$. Over $\mathbb C$, it follows by taking real parts after scalar rotations and using a countable dense set of phases. Consequently
\[
 \|R_nP_{B_n^c}f\|_1
 \le\int g_n\one_{B_n^c}|f|\,d\mu
 \le\varepsilon\|f\|_1.
\]

Multiplicativity and \eqref{eq:goodset} yield, for every $y\in Y$,
\begin{align}
 \|\Phi(R_n)y\|
 &\le\|\Phi(R_nP_{B_n^c})y\|
       +\|\Phi(R_n)p_{B_n}y\|\notag\\
 &\le \gamma\varepsilon\|y\|
       +\gamma M\|p_{B_n}y\|.                    \label{eq:transfer}
\end{align}
By Proposition~\ref{normal}, $\|p_{B_n}y\|\to0$. Thus
\[
 \limsup_{n\to\infty}\|\Phi(R_n)y\|\le \gamma\varepsilon\|y\|.
\]
Since $\varepsilon>0$ is arbitrary, $\Phi(R_n)y\to0$.
\end{proof}

For a positive operator the dyadic compressions decrease to a multiplication operator. The positive differences then satisfy the hypothesis of Lemma~\ref{lem:transfer}.

\begin{proposition}\label{prop:diagonal}
For every $T\in\op(X)$ there is $h_T\in L_\infty(\mu)$ such that
\begin{equation}\label{eq:diagonallimit}
 \Phi(D_n(T))\longrightarrow\rho(h_T)
 \quad\text{strongly on }Y.
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:regular} and linearity, it is enough to consider a positive operator $S$. We first identify the strong limit of $D_n(S)$ on $X$. Refinement of the dyadic partition gives
\[
 0\le D_{n+1}(S)\le D_n(S)\le S.
\]
For $f\ge0$, the sequence $D_n(S)f$ decreases and is dominated by $Sf\in L_1$. It therefore converges in $L_1$. By linearity and uniform boundedness, the limit defines a bounded positive operator $H$ on $X$, and $D_n(S)\to H$ strongly.

For each fixed dyadic cell $A$, the operators $D_n(S)$ commute with $P_A$ for sufficiently large $n$. Hence $H$ commutes with $P_A$. Put $h=H\one$. For every finite dyadic union $A$,
\[
 H\one_A=\one_Ah.
\]
Such unions approximate every measurable set in measure. Boundedness of $H$ and absolute continuity of the integral of $h\in L_1$ therefore give this identity for every measurable $A$. Since
\[
 \int_Ah\,d\mu=\|H\one_A\|_1\le\|H\|\mu(A),
\]
we have $h\in L_\infty(\mu)$. Density of simple functions now gives $H=M_h$.

For $R_n=D_n(S)-H$ we have $R_n\ge0$, $\|R_n\|\le\|S\|$ and $R_n\one\to0$ in $L_1$. Lemma~\ref{lem:transfer} now gives the asserted strong limit.

\end{proof}

If $B$ commutes with the image of each multiplier, then every dyadic compression of a lift of $B$ still has image $B$. Proposition~\ref{prop:diagonal} therefore determines the commutant.

\begin{proposition}\label{prop:commutant}
The representation $\rho:L_\infty(\mu)\to\op(Y)$ is injective, and
\begin{equation}\label{eq:commutant}
 \rho(L_\infty(\mu))'=\rho(L_\infty(\mu)).
\end{equation}
\end{proposition}

\begin{proof}
Suppose that $\rho(f)=0$ for some nonzero $f\in L_\infty(\mu)$. Choose $\varepsilon>0$ and a set $A$ of positive measure on which $|f|\ge\varepsilon$. The function $b=\one_A/f$, set to zero off $A$, is bounded. Hence
\[
 p_A=\rho(b)\rho(f)=0.
\]
This contradicts \eqref{eq:fullsupport} and Lemma~\ref{lem:basic}. Therefore $\rho$ is injective.

Now let $B\in\op(Y)$ commute with every $\rho(f)$. Surjectivity gives $T\in\op(X)$ with $\Phi(T)=B$. For every $n$,
\[
 \Phi(D_n(T))
 =\sum_{A\in\mathcal P_n}p_ABp_A
 =B\sum_{A\in\mathcal P_n}p_A=B.
\]
Proposition~\ref{prop:diagonal} gives $B=\rho(h_T)$ for some $h_T\in L_\infty(\mu)$. The reverse inclusion in \eqref{eq:commutant} follows from commutativity.
\end{proof}

The next proposition identifies $Y$ with each of its nonzero cyclic subspaces.

\begin{proposition}\label{prop:separable}
For each $0\ne y\in Y$, let $\lambda_y(B)=N(p_By)$. Then $\lambda_y\ll\mu$, and there is a measurable $A$ with $\mu(A)>0$ such that
\[
 Z_y=p_AY,\qquad Y\simeq Z_y\simeq L_1(\lambda_y).
\]
\end{proposition}

\begin{proof}
Fix $0\ne y\in Y$. By Lemma~\ref{lem:cyclic} and Proposition~\ref{prop:commutant}, $Q_y=\rho(h)$ for some $h\in L_\infty(\mu)$. Since $\rho$ is injective,
\[
 \rho(h^2)=Q_y^2=Q_y=\rho(h)
 \quad\Longrightarrow\quad h^2=h
 \quad\Longrightarrow\quad h=\one_A\quad\text{a.e.}
\]
Here $\mu(A)>0$ since $Q_yy=y\ne0$. Thus $Z_y=Q_yY=p_AY\simeq Y$ by \eqref{eq:fullsupport} and Lemma~\ref{lem:basic}. The proof of Lemma~\ref{lem:cyclic} gives $\lambda_y\ll\mu$, and \eqref{eq:cyclicJ} identifies $L_1(\lambda_y)$ with $(Z_y,N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lone-target}]
Fix $0\ne y\in Y$. By Proposition~\ref{prop:separable}, $Y\simeq Z_y$. Since $Z_y$ is separable by Lemma~\ref{lem:cyclic}, so is $Y$.
\end{proof}

The atomic and nonatomic parts of a standard probability space yield a finite direct sum to which the interval result applies.

\begin{corollary}
For every standard probability space $(S,\mu)$, $L_1(S,\mu)$ has SHAI.
\end{corollary}
\begin{proof}
The atoms give a finite-dimensional space or $\ell_1$, and the nonatomic part, when nonzero, gives a copy of $L_1(0,1)$ by the standard nonatomic probability space isomorphism theorem. This copy has SHAI by Corollary~\ref{thm:main}(\ref{item:lone}). Apply finite-sum stability to the nonzero summands.
\end{proof}

\section{The Calkin algebra and closed one-sided ideals}\label{sec:calkin}

Let $H$ be a separable infinite-dimensional Hilbert space. We first prove the representation theorem for the Calkin algebra. We then show how a noninjective full quotient for a closed left ideal of $\op(H)$ would give such a representation. Write

\[
 \Q(H)=\op(H)/\K(H),\qquad q:\op(H)\longrightarrow\Q(H)
\]
for the Calkin algebra and its quotient map \cite{Calkin}.

\subsection{Representations of the Calkin algebra}

Over $\mathbb C$, the almost matrix units of Ghasemi and Koszmider give an isometric $*$-embedding of $\K(\ell_2(\cc))$ into $\Q(H)$ \cite[Lemmas~2.11 and~2.14]{GK}. Since $\Q(H)$ is simple, a nonzero bounded representation is faithful on these matrix units. The row and column estimates for $(e_{\alpha 0})_\alpha$ and $(e_{0\alpha})_\alpha$ then yield the maps $S,R$ by Lemma~\ref{lem:complement}. Our proof constructs explicit lifts on $H$ over both scalar fields. Subsection~\ref{sec:bounded} uses these lifts to control operators on a possibly nonseparable one-sided ideal.

The row and column norm estimates in the Calkin algebra give an embedding of $\ell_2(\Gamma)$ and a bounded left inverse once their images satisfy the product relation below. For an index set $\Gamma$, let $c_{00}(\Gamma)$ denote the finitely supported scalar families.

\begin{lemma}\label{lem:complement}
Let $Y\ne\{0\}$ be a Banach space and let $P\in\op(Y)$ be a nonzero projection. Suppose that $V_\alpha,W_\alpha\in\op(Y)$, $\alpha\in\Gamma$, satisfy
\begin{equation}\label{eq:inverse}
 W_\alpha V_\beta=\delta_{\alpha\beta}P.
\end{equation}
Suppose further that constants $C_V,C_W>0$ satisfy
\begin{align}
 \left\|\sum_{\alpha\in F}a_\alpha V_\alpha\right\|
 &\le C_V\left(\sum_{\alpha\in F}|a_\alpha|^2\right)^{1/2},\notag\\
 \left\|\sum_{\alpha\in F}a_\alpha W_\alpha\right\|
 &\le C_W\left(\sum_{\alpha\in F}|a_\alpha|^2\right)^{1/2}       \label{eq:hilbertbounds}
\end{align}
for every finite $F\subseteq\Gamma$ and every scalar family $(a_\alpha)_{\alpha\in F}$. Then there are bounded operators
\[
 S:\ell_2(\Gamma)\longrightarrow Y,\qquad
 R:Y\longrightarrow\ell_2(\Gamma)
\]
such that $RS=\id_{\ell_2(\Gamma)}$, $\|S\|\le C_V$, and $\|R\|\le C_W$. In particular, $S\ell_2(\Gamma)$ is complemented in $Y$ by a projection of norm at most $C_VC_W$.
\end{lemma}

\begin{proof}
Choose a unit vector $\xi\in PY$ and, by Hahn--Banach, a functional $f\in Y^*$ with $\|f\|=f(\xi)=1$. Thus $P\xi=\xi$. For $a\in c_{00}(\Gamma)$, set
\[
 Sa=\sum_{\alpha\in\Gamma}a_\alpha V_\alpha\xi.
\]
The first estimate in \eqref{eq:hilbertbounds} gives $\|Sa\|\le C_V\|a\|_2$. Hence $S$ extends to $\ell_2(\Gamma)$ with the same bound.

For $y\in Y$, define $(Ry)_\alpha=f(W_\alpha y)$. For every finite $F\subseteq\Gamma$, the second estimate in \eqref{eq:hilbertbounds} gives
\begin{align*}
 \left(\sum_{\alpha\in F}|f(W_\alpha y)|^2\right)^{1/2}
 &=\sup_{\sum_{\alpha\in F}|b_\alpha|^2\le1}
   \left|f\left(\sum_{\alpha\in F}b_\alpha W_\alpha y\right)\right|\\
 &\le C_W\|y\|.
\end{align*}
Taking the supremum over finite $F$ shows that $Ry\in\ell_2(\Gamma)$ and $\|R\|\le C_W$.

For $a\in c_{00}(\Gamma)$, equation~\eqref{eq:inverse} gives
\[
 (RSa)_\alpha=\sum_\beta a_\beta f(W_\alpha V_\beta\xi)=a_\alpha.
\]
By density, $RS=I_{\ell_2(\Gamma)}$. Hence $(SR)^2=SR$, $(SR)Y=S\ell_2(\Gamma)$, and $\|SR\|\le C_VC_W$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:calkin}]
We construct operators satisfying Lemma~\ref{lem:complement} with $|\Gamma|=\cc$ and $C_V=C_W=\|\pi\|$. Identify $H$ with $\ell_2(\mathbb N)$. Choose an almost disjoint family $(M_\alpha)_{\alpha\in\Gamma}$ with $|\Gamma|=\cc$. For $M\subseteq\mathbb N$, let $H_M$ be the closed coordinate subspace supported on $M$, and let $P_M$ be the orthogonal projection onto $H_M$. For each $\alpha$, choose an isometry $U_\alpha:H\to H$ with range $H_{M_\alpha}$. Then
\[
 U_\alpha^*U_\alpha=\id_H,\qquad
 U_\alpha^*U_\beta\in\F(H)\quad(\alpha\ne\beta).
\]
For the second assertion, use
\[
 U_\alpha^*U_\beta
 =U_\alpha^*P_{M_\alpha}P_{M_\beta}U_\beta
\]
and the finite rank of $P_{M_\alpha}P_{M_\beta}$.

Put
\[
 V_\alpha=\pi(q(U_\alpha)),\qquad
 W_\alpha=\pi(q(U_\alpha^*)).
\]
Put $P=\pi(q(\id_H))$. This is a nonzero projection: if $P=0$, then $\pi(a)=P\pi(a)=0$ for every $a\in\Q(H)$, contrary to the hypothesis. Since $q$ annihilates finite-rank operators, equation~\eqref{eq:inverse} holds with this $P$. We estimate the two families separately without assuming that $\pi$ preserves adjoints.

To verify \eqref{eq:hilbertbounds}, fix a finite $F\subseteq\Gamma$ and set
\[
 N_{\alpha,F}
 =M_\alpha\setminus
   \bigcup_{\substack{\beta\in F\\\beta\ne\alpha}}M_\beta,
 \qquad U_{\alpha,F}=P_{N_{\alpha,F}}U_\alpha.
\]
The sets $N_{\alpha,F}$ are pairwise disjoint, and $M_\alpha\setminus N_{\alpha,F}$ is finite. Thus $U_\alpha-U_{\alpha,F}$ has finite rank. The operators $U_{\alpha,F}$ have pairwise orthogonal ranges and norm at most one. For $x\in H$,
\[
 \left\|\sum_{\alpha\in F}a_\alpha U_{\alpha,F}x\right\|^2
 =\sum_{\alpha\in F}|a_\alpha|^2\|U_{\alpha,F}x\|^2
 \le\left(\sum_{\alpha\in F}|a_\alpha|^2\right)\|x\|^2.
\]
Consequently,
\begin{equation}\label{eq:hilbertnorm}
 \left\|\sum_{\alpha\in F}a_\alpha U_{\alpha,F}\right\|\le\|a\|_2,
 \qquad
 \left\|\sum_{\alpha\in F}a_\alpha U_{\alpha,F}^*\right\|\le\|a\|_2.
\end{equation}
The second inequality follows by taking the adjoint of the first with coefficients $\overline{a_\alpha}$.

Although the contractions $U_{\alpha,F}$ depend on $F$, their images, and the images of their adjoints, in $\Q(H)$ are fixed. Applying $\pi q$ to \eqref{eq:hilbertnorm} proves \eqref{eq:hilbertbounds} with $C_V=C_W=\|\pi\|$. Lemma~\ref{lem:complement} gives $S,R$ with the required bounds, and $SR$ is the desired projection.

Finally, the map
\[
 \op(\ell_2(\Gamma))\longrightarrow\op(Y),\qquad T\longmapsto STR
\]
is injective, because $R(STR)S=T$. Each subset of $\Gamma$ determines a different coordinate projection on $\ell_2(\Gamma)$. Hence $|\op(Y)|\ge2^{|\Gamma|}=2^\cc$.
\end{proof}

Horv\'ath proved SHAI for Hilbert spaces of arbitrary density over both scalar fields \cite[Theorem~1.3 and Remark~2.16]{Horvath}. Theorem~\ref{prop:calkin} also recovers the separable case: a noninjective surjection from $\op(H)$ would factor through $\Q(H)$ by continuity and Lemma~\ref{lem:basic}(2), contradicting the cardinality bound in Lemma~\ref{lem:basic}(3) when $H$ is infinite-dimensional. In finite dimensions the full matrix algebra is simple.

\subsection{Left multiplication and the Calkin quotient}\label{sec:compactproof}

Let $E$ be a nonzero norm-closed left ideal of $\op(H)$. Left multiplication defines a unital homomorphism from $\op(H)$ to $\op(E)$ by
\[
 \Lambda_A(T)=AT\qquad(A\in\op(H),\ T\in E),\qquad
 \|\Lambda_A\|\le\|A\|.
\]

To obtain a representation of $\Q(H)$, we must show that composition with $\Phi$ annihilates left multiplication by compact operators. The range of left multiplication by a rank-one orthogonal projection is a Hilbert space, so the argument begins with Lemma~\ref{lem:corner}.

\begin{proposition}\label{prop:annihilation}
If $\Phi:\op(E)\to\op(Y)$ is a surjective noninjective algebra homomorphism, with $Y\ne\{0\}$, then
\[
 \Phi(\Lambda_A)=0\qquad(A\in\K(H)).
\]
Consequently,
\[
 \pi(q(A))=\Phi(\Lambda_A)\qquad(A\in\op(H))
\]
defines a bounded unital algebra homomorphism $\pi:\Q(H)\to\op(Y)$ with $\|\pi\|\le\|\Phi\|$.
\end{proposition}

\begin{proof}
Let $P$ be a rank-one orthogonal projection on $H$. Its left action $\Lambda_P$ is a bounded projection on $E$. The range $\Lambda_PE$ is closed in $\op(H)$ because it is closed in the norm-closed space $E$. For a unit vector $e$ spanning $PH$, the map $f\mapsto [x\mapsto f(x)e]$ identifies $H^*$ isometrically with $\op(H,PH)$. Thus $\Lambda_PE$ is a closed subspace of a Hilbert space. If this range is nonzero, it has SHAI by Horv\'ath's Hilbert-space theorem \cite[Theorem~1.3 and Remark~2.16]{Horvath}; Lemma~\ref{lem:corner} then gives $\Phi(\Lambda_P)=0$. For zero range this equality holds as well.

If $A$ has rank one and $P$ is the orthogonal projection onto $\ran A$, then $PA=A$ and
\[
 \Phi(\Lambda_A)=\Phi(\Lambda_P)\Phi(\Lambda_A)=0.
\]
Linearity gives $\Phi(\Lambda_A)=0$ for $A\in\F(H)$. Since $\overline{\F(H)}=\K(H)$ and $\|\Lambda_A\|\le\|A\|$, the same holds for $A\in\K(H)$.

The formula for $\pi$ is therefore well defined and is multiplicative because $\Lambda_{AB}=\Lambda_A\Lambda_B$. Lemma~\ref{lem:basic} makes it unital. For every $K\in\K(H)$,
\[
 \|\pi(q(A))\|
 =\|\Phi(\Lambda_{A+K})\|
 \le\|\Phi\|\|A+K\|.
\]
Taking the infimum over $K$ proves $\|\pi(q(A))\|\le\|\Phi\|\|q(A)\|$.
\end{proof}

\subsection{Counting lifts for closed one-sided ideals}\label{sec:bounded}

Let $E$ be a nonzero norm-closed left ideal of $\op(H)$ and put $E_0=E\cap\K(H)$. The subspace $E_0$ is separable. Also $|E|=\cc$, since $E$ contains a nonzero scalar line and each operator on $H$ is determined by countably many matrix entries. We use the family $(M_\alpha)_{\alpha\in\Gamma}$ and the isometries $U_\alpha$ from the proof of Theorem~\ref{prop:calkin}, with $|\Gamma|=\cc$.

For an ideal $E$ that may be nonseparable, we count restrictions of lifts to $E_0$. There are at most $\cc$ such restrictions. The support estimates below show that two lifts agreeing on $E_0$ must give the same diagonal coefficients except on a countable set. This will rule out the $2^\cc$ choices of binary coefficients supplied by the Calkin representation.

Deleting finitely many overlaps makes a finite collection of the ranges $U_\alpha H$ orthogonal. A functional that vanishes on $E_0$ does not detect the resulting finite-rank changes.

\begin{lemma}\label{lem:scalar-support}
If $g\in E^*$ vanishes on $E_0$, then
\[
 \sup_{F\subseteq\Gamma\text{ finite}}
 \sum_{\alpha\in F}\|g\Lambda_{U_\alpha}\|^2\le\|g\|^2.
\]
In particular, $g\Lambda_{U_\alpha}=0$ for all but countably many $\alpha$.
\end{lemma}

\begin{proof}
Fix a finite $F\subseteq\Gamma$. Delete the finitely many overlaps between the sets $M_\alpha$, $\alpha\in F$, as in the proof of Theorem~\ref{prop:calkin}. The resulting contractions $U_{\alpha,F}$ have mutually orthogonal ranges, and $U_\alpha-U_{\alpha,F}$ has finite rank. For $X_\alpha\in E$ with $\|X_\alpha\|\le1$ and scalars $a_\alpha$, orthogonality gives
\begin{equation}\label{eq:variable-columns}
 \left\|\sum_{\alpha\in F}a_\alpha U_{\alpha,F}X_\alpha\right\|
 \le\left(\sum_{\alpha\in F}|a_\alpha|^2\right)^{1/2}.
\end{equation}
Indeed, orthogonality gives
\[
 \Big\|\sum_{\alpha\in F}a_\alpha U_{\alpha,F}X_\alpha h\Big\|^2
 =\sum_{\alpha\in F}|a_\alpha|^2\|U_{\alpha,F}X_\alpha h\|^2
 \le\|h\|^2\sum_{\alpha\in F}|a_\alpha|^2.
\]
Since $E$ is a left ideal and $U_\alpha-U_{\alpha,F}$ has finite rank, $(U_\alpha-U_{\alpha,F})X_\alpha\in E\cap\F(H)\subseteq E_0$. Thus \eqref{eq:variable-columns} gives
\[
 \left|\sum_{\alpha\in F}a_\alpha g(U_\alpha X_\alpha)\right|
 \le\|g\|\left(\sum_{\alpha\in F}|a_\alpha|^2\right)^{1/2}.
\]
Scalar $\ell_2$ duality bounds $\sum_{\alpha\in F}|g(U_\alpha X_\alpha)|^2$ by $\|g\|^2$. Choosing the $X_\alpha$ independently to approximate the norms of the functionals $g\Lambda_{U_\alpha}$ proves the assertion. For every positive integer $n$, only finitely many of these norms can be at least $1/n$. Their nonzero set is therefore countable.
\end{proof}

The matrix coefficients on $H$ form a countable family separating the points of $E$. They let us choose one exceptional set of indices for an operator on $E$.

\begin{proposition}\label{prop:operator-support}
If $T\in\op(E)$ and $T|_{E_0}=0$, then
\[
 \big|\{\alpha\in\Gamma:T\Lambda_{U_\alpha}\ne0\}\big|\le\aleph_0.
\]
\end{proposition}

\begin{proof}
Fix an orthonormal basis $(e_n)$ of $H$. The matrix coefficient functionals $f_{ij}(A)=\langle Ae_j,e_i\rangle$ form a countable family separating the points of $E$. Each $f_{ij}T$ vanishes on $E_0$. By Lemma~\ref{lem:scalar-support}, there is a countable set $C_{ij}$ such that $f_{ij}T\Lambda_{U_\alpha}=0$ whenever $\alpha\notin C_{ij}$. Outside the countable union of these sets, every matrix coefficient of $T(U_\alpha A)$ vanishes for every $A\in E$. Hence $T\Lambda_{U_\alpha}=0$. The exceptional set is independent of $A$.
\end{proof}

We will index lifts by binary sequences on $\Gamma$ and group them according to their restrictions to $E_0$. The counting argument uses the number of countable modifications of a single sequence.

\begin{lemma}\label{lem:fibres}
Let $|\Gamma|=\cc$ and $d:\{0,1\}^\Gamma\to D$ with $|D|\le\cc$. Then there exist $a,b\in\{0,1\}^\Gamma$ such that
\[
 d(a)=d(b),\qquad |\{\alpha\in\Gamma:a_\alpha\ne b_\alpha\}|>\aleph_0.
\]
\end{lemma}
\begin{proof}
Each $a$ has at most $\cc$ countable modifications: there are at most $\cc^{\aleph_0}=\cc$ countable subsets of $\Gamma$ and at most $\cc$ assignments on each. If every fibre lay among the countable modifications of one of its elements, their union would have cardinality at most $\cc$, whereas the domain has cardinality $2^\cc$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ideals}]
First let $E$ be a nonzero norm-closed left ideal of $\op(H)$. Suppose that $\Phi:\op(E)\to\op(Y)$ is surjective and noninjective, with $Y\ne\{0\}$. Proposition~\ref{prop:annihilation} gives a bounded unital representation $\pi:\Q(H)\to\op(Y)$ satisfying $\pi(q(A))=\Phi(\Lambda_A)$ for all $A\in\op(H)$.

Set $V_\alpha=\pi(q(U_\alpha))$. The proof of Theorem~\ref{prop:calkin} gives maps
\[
 S:\ell_2(\Gamma)\longrightarrow Y,\qquad
 R:Y\longrightarrow\ell_2(\Gamma),\qquad RS=\id,
\]
with $Se_\alpha=V_\alpha\xi$ for a fixed unit vector $\xi\in Y$. In particular, $V_\alpha\xi\ne0$ for every $\alpha$.
For $a\in\{0,1\}^\Gamma$, let $D_a$ be the corresponding diagonal operator on $\ell_2(\Gamma)$, and put $B_a=SD_aR$. Then
\begin{equation}\label{eq:diagonal-action}
 B_aV_\alpha\xi=a_\alpha V_\alpha\xi.
\end{equation}
By surjectivity, choose $T_a\in\op(E)$ with $\Phi(T_a)=B_a$.

Since $E_0$ is separable, each $T_a|_{E_0}$ is determined by its values on a countable dense set. Thus
\[
 \big|\{T_a|_{E_0}:a\in\{0,1\}^\Gamma\}\big|
 \le |E|^{\aleph_0}=\cc.
\]

If $T_a|_{E_0}=T_b|_{E_0}$, Proposition~\ref{prop:operator-support} applied to $T_a-T_b$ gives
\[
 (B_a-B_b)V_\alpha
 =\Phi\big((T_a-T_b)\Lambda_{U_\alpha}\big)=0
\]
outside a countable set. Applying this equality to $\xi$ and using \eqref{eq:diagonal-action} shows that $a_\alpha=b_\alpha$ outside that set.

Taking $d(a)=T_a|_{E_0}$ now contradicts Lemma~\ref{lem:fibres}. This proves the assertion for left ideals.

For right ideals we use transposition. Fix an orthonormal basis of $H$. Let $J$ denote coordinatewise conjugation in this basis (the identity on a real Hilbert space). Define the transpose by $A^{\mathrm t}=JA^*J$. Then transposition is a linear isometric involution on $\op(H)$ satisfying
\[
 (AB)^{\mathrm t}=B^{\mathrm t}A^{\mathrm t}.
\]
If $E$ is a nonzero norm-closed right ideal, then
\[
 E^{\mathrm t}=\{A^{\mathrm t}:A\in E\}
\]
is a nonzero norm-closed left ideal: for $B\in\op(H)$ and $A\in E$, we have $BA^{\mathrm t}=(AB^{\mathrm t})^{\mathrm t}\in E^{\mathrm t}$. The left-ideal case shows that $E^{\mathrm t}$ has the SHAI property. Since $A\mapsto A^{\mathrm t}$ is a Banach-space isomorphism from $E$ onto $E^{\mathrm t}$, the isomorphism invariance of the SHAI property gives the result for $E$.
\end{proof}

\begin{remark}
If $H$ is finite-dimensional, every nonzero one-sided ideal is a finite-dimensional Banach space and has the SHAI property by simplicity of its full operator algebra. The argument above leaves open the corresponding assertion for nonseparable $H$: it uses both separability of $E\cap\K(H)$ and a countable separating family of matrix coefficients on $E$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{thm:main}]
For (\ref{item:lone}), let $\Phi:\op(L_1(0,1))\to\op(Y)$ be a surjective algebra homomorphism with $Y\ne0$. By Theorem~\ref{thm:lone-target}, $Y$ is separable. Over $\mathbb C$, Horv\'ath and Tarcsay's dichotomy \cite[Proposition~3.8]{HT} gives $\ker\Phi=\{0\}$ since $\Phi$ is bounded and nonzero. Over $\mathbb R$, Section~\ref{sec:preliminaries} gives the bounded surjection
\[
 \Phi_{\mathbb C}:\op(L_1((0,1);\mathbb C))\longrightarrow\op(Y_{\mathbb C}).
\]
Since $Y_{\mathbb C}$ is separable, the complex case gives $\ker\Phi_{\mathbb C}=\{0\}$ and hence $\ker\Phi=\{0\}$.

For (\ref{item:compact}) and (\ref{item:bounded}), apply Theorem~\ref{thm:ideals} to the nonzero norm-closed ideals $\K(H)$ and $\op(H)$ of $\op(H)$, respectively.

For (\ref{item:continuous}), the scalar field $\mathbb F$ is a one-dimensional SHAI space. Taking $X=\mathbb F$ in Theorem~\ref{thm:vector} gives the result for $C(K)$.
\end{proof}

\section{Unconditional decompositions and direct sums}\label{sec:decomposition}

\subsection{The decomposition criterion}
Theorem~\ref{criterion-no-lower} compares the cardinality of the full operator algebra with the number of projections obtained from almost disjoint sets of coordinates. For the applications to $L_p(X)$ and $\ell_p(X)$, the required cardinality can be computed from $\B(X)$.

\begin{proposition}\label{operator-cardinality}
For any nonzero Banach space $X$ and $1\le p<\infty$,
\[
 |\B(L_p((0,1);X))|=|\B(\ell_p(X))|=|\B(X)|^{\aleph_0}.
\]
\end{proposition}
\begin{proof}
Put $E=L_p((0,1);X)$. For dyadic intervals $I,J$, define
$j_Ix=\mathbf1_Ix$ and $k_Jf=\int_Jf(t)\,dt$. Both maps are
bounded, and $k_JTj_I\in\B(X)$ for every $T\in\B(E)$.
The countable matrix $(k_JTj_I)_{I,J}$ determines $T$.
Indeed, if it is zero, all dyadic conditional expectations of
$Tj_Ix$ vanish. These expectations converge in Bochner $L_p$
to $Tj_Ix$, so $Tj_Ix=0$. Finite linear combinations of the
$j_Ix$ are dense in $E$, even when $X$ is nonseparable, and
therefore $T=0$. This proves the upper bound.

Let $\mathcal U$ be the closed unit ball of $\B(X)$.
It has the same cardinality as $\B(X)$: the map
$S\mapsto S/(1+\|S\|)$ is injective into $\mathcal U$.
Fix a countable measurable partition $(A_n)$ with all sets of
positive measure. Every sequence $(S_n)\in\mathcal U^{\N}$
defines a bounded multiplier $M_a$, where $a(t)=S_n$ on $A_n$.
Different sequences give different operators, proving the lower
bound. For $\ell_p(X)$, use its usual coordinate inclusions and
projections for the upper bound and block diagonal operators
for the lower bound.
\end{proof}

If a full operator algebra has cardinality at most $\cc$, weak compactness gives a way to sum the images of almost disjoint coordinate projections. We shall use this fact for operators defined on $\ell_\infty$.

\begin{lemma}\label{small-target-weakcompact}
Let $Y\ne\{0\}$ and suppose $|\B(Y)|\le\cc$. Then the underlying
real Banach space of $Y$ contains no isomorphic copy of real
$\ell_\infty$. Every bounded operator $T:\ell_\infty\to Y$ is
weakly compact. Moreover, if $(u_n)$ is the unit vector sequence,
then $\sum_n T u_n$ converges unconditionally in norm.
\end{lemma}
\begin{proof}
Fixing a nonzero vector embeds $Y^*$ into $\B(Y)$ by rank-one
operators. Thus $|Y^*|\le\cc$. In the complex case, taking real
parts identifies complex functionals with real functionals on the
underlying real space: the inverse sends $g$ to
$[y\mapsto g(y)-i g(iy)]$. The real dual therefore also has
cardinality at most $\cc$.

The ultrafilter argument in the proof of Lemma~\ref{lem:basic}(3) gives $|(\ell_\infty(\mathbb R))^*|\ge 2^{\cc}$. By the real Hahn--Banach theorem, an embedding of real $\ell_\infty$ into the underlying real space of $Y$ would violate this bound on the size of the real dual of $Y$.

Rosenthal's theorem now makes every bounded real operator from
$\ell_\infty$ into $Y$ weakly compact; see
\cite{RosenthalDisjoint} and \cite[Section 3, Proposition 2]{Kalton1974}.
For a complex operator, apply the real statement to its real and
imaginary input parts. Finally, a weakly compact operator from
$\ell_\infty$ maps its unit vectors to an unconditionally
norm-summable sequence, in the sense that all scalar bounded
coefficient series converge; see
\cite[Section 3, Proposition 1]{Kalton1974}.
This last assertion does not say that the sum equals $T\mathbf1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion-no-lower}]
Suppose $\Phi:\B(E)\to\B(Y)$ is a singular full quotient. It is bounded, and $|\B(Y)|\le\cc$. By Lemma~\ref{lem:corner}, every single-block projection has zero image. Summing gives $\Phi(P_F)=0$ for finite $F$. Put $q_\alpha=\Phi(P_{A_\alpha})$. The factorization and almost disjointness assumptions give
\[
 \Phi(V_\alpha)q_\alpha\Phi(U_\alpha)=I_Y,\qquad
 q_\alpha q_\beta=\Phi(P_{A_\alpha\cap A_\beta})=0
 \quad(\alpha\ne\beta).
\]
Thus the $q_\alpha$ are nonzero pairwise annihilating idempotents. Finite disjointization gives
\begin{equation}\label{rosenthal-finite-bound}
 \left\|\sum_{\alpha\in F}q_\alpha\right\|
 \le \|\Phi\|K\qquad(F\subseteq\Gamma\text{ finite}),
 \quad K=\sup_A\|P_A\|.
\end{equation}

Unconditionality supplies a bounded diagonal homomorphism
\[
 D:\ell_\infty(\N)\longrightarrow\B(E),\qquad
 D(a)x=\sum_n a_nP_{\{n\}}x.
\]
In particular, $D(\mathbf1_A)=P_A$.
Fix any sequence of distinct indices $(\alpha_n)$ and put
\[
 B_n=A_{\alpha_n}\setminus\bigcup_{j<n}A_{\alpha_j}.
\]
These sets are disjoint, and each deleted set is finite.
Thus $\Phi(P_{B_n})=q_{\alpha_n}$. For any fixed $y\in Y$,
the map
\[
 T_y:\ell_\infty\longrightarrow Y,\qquad
 T_y(a)=\Phi\!\left(D\!\left(\sum_n a_n\mathbf1_{B_n}\right)\right)y
\]
is bounded. The inner sum is a bounded scalar sequence defined
pointwise on the disjoint sets $B_n$; it is not a presumed
operator-norm limit. Lemma~\ref{small-target-weakcompact} shows
that $\sum_n q_{\alpha_n}y=\sum_n T_yu_n$ converges
unconditionally in norm.

Since this holds for every sequence of distinct indices,
for each $\varepsilon>0$ only finitely many $\alpha$ can satisfy
$\|q_\alpha y\|\ge\varepsilon$. Thus only countably many
$q_\alpha y$ are nonzero, and the series over all these indices
is unconditionally convergent by the same argument. For every
$J\subseteq\Gamma$ we may therefore define
\[
 Q_Jy=\sum_{\alpha\in J}q_\alpha y.
\]
The finite subsums converge in norm at each $y$, and \eqref{rosenthal-finite-bound} gives $\|Q_J\|\le\|\Phi\|K$. Pairwise annihilation yields $Q_J^2=Q_J$ and
\[
 Q_Jq_\beta=q_\beta Q_J=\one_J(\beta)q_\beta .
\]
Since $q_\beta\ne0$, distinct $J$ give distinct $Q_J$. Hence $2^\cc\le|\B(Y)|\le\cc$, a contradiction.
\end{proof}

For a subsymmetric basis, an infinite subsequence spans a complemented copy of the original space. This gives an application of Theorem~\ref{criterion-no-lower} to one-dimensional blocks.

\begin{corollary}\label{cor:subsymmetric}
Every Banach space with a subsymmetric Schauder basis has SHAI.
\end{corollary}
\begin{proof}
For an infinite basis, the one-dimensional coordinate blocks are unconditional and every infinite subsequence is equivalent to the full basis. Its coordinate span is therefore a complemented copy of the space. The space is separable, so its operator algebra has cardinality at most $\cc$. Theorem~\ref{criterion-no-lower} now applies. The finite-dimensional assertion follows from simplicity of the full matrix algebra.
\end{proof}

This removes the finite-cotype hypothesis of \cite[Corollary~1.5]{JPS}.

\subsection{Finite and countable direct sums}\label{sec:sums}

The following consequence uses the stability of the SHAI property under finite direct sums, due to Horv\'ath \cite[Proposition~1.6]{Horvath}. We apply it to the spaces of Corollary~\ref{thm:main} and Theorem~\ref{thm:ideals}.

\begin{corollary}\label{cor:finite-sums}
Let $X_1,\ldots,X_n$ be nonzero Banach spaces over the same field $\mathbb F\in\{\mathbb R,\mathbb C\}$. Suppose that each $X_j$ is $L_1(0,1)$, $C(K_j)$ for some nonempty compact metrizable $K_j$, or a nonzero norm-closed one-sided ideal of $\op(H_j)$ in the operator norm for some separable infinite-dimensional Hilbert space $H_j$. Then the finite Banach-space direct sum $X_1\oplus\cdots\oplus X_n$ has the SHAI property. In particular, this holds for
\[
 L_1(0,1)\oplus\K(\ell_2),\qquad
 L_1(0,1)\oplus\op(\ell_2).
\]
\end{corollary}

\begin{proof}
Each summand has SHAI by Corollary~\ref{thm:main} and Theorem~\ref{thm:ideals}, so the conclusion follows from finite-sum stability.
\end{proof}

On $\ell_p(X)$ every infinite selection of coordinates can be reindexed by $\mathbb N$. The decomposition theorem therefore applies as soon as the coordinate spaces have SHAI and $X$ is separable.

\begin{corollary}\label{thm:lp-stability}
If $X$ is a nonzero separable SHAI space, then $\ell_p(X)$ has SHAI for $1\le p<\infty$.
\end{corollary}
\begin{proof}
For $A=\{a_1<a_2<\cdots\}\subset\mathbb N$, coordinate insertion and restriction satisfy
\[
 (J_Ax)_{a_k}=x_k,\quad (J_Ax)_j=0\ (j\notin A),\quad
 R_Az=(z_{a_k})_k,\quad R_AP_AJ_A=I_{\ell_p(X)},
\]
where $P_A$ is the coordinate projection. Each block is $X$, and $\ell_p(X)$ is separable. Theorem~\ref{criterion-no-lower} applies.
\end{proof}

The two disjoint-support estimates for $\ell_p$ give the following additional information on the target, even when $X$ is nonseparable.

\begin{proposition}\label{prop:lp-target-copy}
Let $X\ne0$, $1\le p<\infty$, $E=\ell_p(X)$, and let $P_n$ be the $n$th coordinate projection. Suppose $\Phi:\op(E)\to\op(Y)$ is a surjective algebra homomorphism with $Y\ne0$ and $\Phi(P_n)=0$ for all $n$. Then there are bounded operators
\[
 S:\ell_p(\cc)\to Y,\qquad R:Y\to\ell_p(\cc),\qquad RS=I_{\ell_p(\cc)}.
\]
\end{proposition}
\begin{proof}
Write $P_A$ for the coordinate projection indexed by $A$. The hypothesis gives $\Phi(P_F)=0$ for finite $F$. Let $\kappa$ be a uniform lifting constant for $\Phi$, set $C=\kappa\|\Phi\|$, and let $p'$ be conjugate to $p$. Choose an almost disjoint family $(A_\alpha)_{\alpha\in\Gamma}$ with $|\Gamma|=\cc$ and put $q_\alpha=\Phi(P_{A_\alpha})$. Reindexing gives $E\simeq P_{A_\alpha}E$, so Lemma~\ref{lem:basic}(4) gives $q_\alpha\ne0$. The $q_\alpha$ annihilate one another because the intersections are finite.
For finite $F\subset\Gamma$, remove from each $A_\alpha$ its intersections with the other members indexed by $F$. The disjoint sets $D_\alpha$ that remain satisfy $\Phi(P_{D_\alpha})=q_\alpha$. Put $Q_\alpha=P_{D_\alpha}$. The disjoint-support estimates for $\ell_p$ give

\begin{align}
 \left\|\sum_{\alpha\in F}A_\alpha'Q_\alpha\right\|
 &\le \big\|(\|A_\alpha'\|)_{\alpha\in F}\big\|_{\ell_{p'}(F)},\notag\\
 \left\|\sum_{\alpha\in F}Q_\alpha A_\alpha'\right\|
 &\le \big\|(\|A_\alpha'\|)_{\alpha\in F}\big\|_{\ell_p(F)}.
 \label{eq:lp-source-estimates}
\end{align}

Lifting arbitrary $B_\alpha\in\op(Y)$ and applying $\Phi$ to
\eqref{eq:lp-source-estimates} yields
\begin{align}
 \left\|\sum_{\alpha\in F}B_\alpha q_\alpha\right\|
 &\le C\big\|(\|B_\alpha\|)_{\alpha\in F}\big\|_{\ell_{p'}(F)},\notag\\
 \left\|\sum_{\alpha\in F}q_\alpha B_\alpha\right\|
 &\le C\big\|(\|B_\alpha\|)_{\alpha\in F}\big\|_{\ell_p(F)}.
 \label{eq:lp-target-estimates}
\end{align}
The constant $C$ is independent of $F$.

Apply the first inequality to rank-one maps taking each $q_\alpha y$ to a nonnegative multiple of a fixed unit vector, and the second to rank-one maps taking that unit vector to prescribed $y_\alpha\in q_\alpha Y$. The duality argument in Proposition~\ref{normal}, adapted from \cite[proof of Theorem~1.4]{JPS}, gives
\[
 \Big(\sum_{\alpha\in F}\|q_\alpha y\|^p\Big)^{1/p}\le C\|y\|,
 \qquad
 \Big\|\sum_{\alpha\in F}y_\alpha\Big\|\le C\Big(\sum_{\alpha\in F}\|y_\alpha\|^p\Big)^{1/p}.
\]

For each $\alpha\in\Gamma$, choose a unit vector $u_\alpha\in q_\alpha Y$ and a functional $f_\alpha\in Y^*$ with $\|f_\alpha\|=f_\alpha(u_\alpha)=1$. Define
\[
 Sa=\sum_{\alpha\in\Gamma}a_\alpha u_\alpha
 \quad(a\in c_{00}(\Gamma)),\qquad
 Ry=(f_\alpha(q_\alpha y))_{\alpha\in\Gamma}
 \quad(y\in Y).
\]

The bounds above give $\|Sa\|\le C\|a\|_p$ and $\|Ry\|_p\le C\|y\|$, so $S$ extends by density. For $a\in c_{00}(\Gamma)$, pairwise annihilation gives $(RSa)_\alpha=a_\alpha f_\alpha(u_\alpha)=a_\alpha$. Thus $RS=I_{\ell_p(\Gamma)}$, and $SR$ projects onto $S\ell_p(\Gamma)$.
\end{proof}

Applying countable-sum stability to the separable spaces of Corollary~\ref{thm:main} gives the following examples.

\begin{corollary}\label{cor:lp-examples}
For every $1\le p<\infty$ and every nonempty compact metrizable space $K$, the spaces
\[
 \ell_p\bigl(L_1(0,1)\bigr),\qquad \ell_p\bigl(C(K)\bigr),
 \qquad\text{and}\qquad
 \ell_p\bigl(\K(\ell_2)\bigr)
\]
have the SHAI property over both $\mathbb R$ and $\mathbb C$.
\end{corollary}

\begin{proof}
The spaces $L_1(0,1)$, $C(K)$, and $\K(\ell_2)$ are separable (for $C(K)$ use metrizability of $K$), and each has SHAI by Corollary~\ref{thm:main}. Apply Corollary~\ref{thm:lp-stability}.
\end{proof}

Write $c_0(X)$ for the space of sequences $(x_n)$ in $X$ with $\|x_n\|\to0$, equipped with the supremum norm. We apply Proposition~\ref{prop:packing} to its coordinate projections.

\begin{corollary}\label{cor:null}
If $X$ is separable and has SHAI, then $c_0(X)$ has SHAI.
\end{corollary}
\begin{proof}
Use initial coordinate truncations as $Q_n$. Their ranges are finite sums of $X$ and have SHAI by the finite-sum argument. Partition $\mathbb N$ into infinite sets and use reindexing into each set and restriction back as $J_n,R_n$. Disjoint supports give $K=1$.
\end{proof}

For a closed one-sided ideal $E$, the sums $c_0(E)$ and $\ell_p(E)$ can also be treated when $E$ is nonseparable. We apply the argument of Subsection~\ref{sec:bounded} to the coordinate operators of a lift.

\begin{theorem}\label{thm:ideal-sums}
Let $H$ be a separable infinite-dimensional Hilbert space and let $E$ be a nonzero norm-closed one-sided ideal of $\op(H)$. Then $c_0(E)$ and $\ell_p(E)$ for $1\le p<\infty$ have the SHAI property. In particular this holds for $E=\op(\ell_2)$.
\end{theorem}
\begin{proof}
Let $Z$ denote either $c_0(E)$ or $\ell_p(E)$ with $1\le p<\infty$. Coordinatewise transposition reduces the assertion to left ideals. Write $Z_0$ for the corresponding sum of $E_0=E\cap\K(H)$, and $L_A$ for coordinatewise left multiplication by $A$. Suppose $\Phi:\op(Z)\to\op(Y)$ is a noninjective surjection with $Y\ne0$. For every rank-one orthogonal projection $P$, the range of $L_P$ is the corresponding sequence sum of the separable Hilbert space $PE$. If nonzero it has SHAI by Corollary~\ref{thm:lp-stability} and Corollary~\ref{cor:null}. Thus $\Phi(L_P)=0$ by Lemma~\ref{lem:corner}, including trivially the zero-range case. Factoring rank-one operators through such projections and taking sums and limits shows that $q(A)\mapsto\Phi(L_A)$ is a bounded unital representation of $\Q(H)$.

We verify the support assertion needed for counting lifts. For $T\in\op(Z)$ annihilating $Z_0$, let $T_{ij}$ be its coordinate operators from $E$ to $E$. Every $T_{ij}$ annihilates $E_0$. By Proposition~\ref{prop:operator-support}, outside a single countable union of exceptional sets, $T_{ij}\Lambda_{U_\alpha}=0$ for every $i,j$. Consequently $TL_{U_\alpha}=0$ there, first on finitely supported vectors and then on $Z$ by density.

Apply Theorem~\ref{prop:calkin} and its construction to the above representation. As in \eqref{eq:diagonal-action}, for every binary family $a$ on $\Gamma$ there is a lift $T_a$ whose image acts by $a_\alpha$ on the nonzero vector $\Phi(L_{U_\alpha})\xi$. There are at most $\cc$ restrictions $T_a|_{Z_0}$ since $Z_0$ is separable and $|Z|\le |E|^{\aleph_0}=\cc$. Equal restrictions imply $ (T_a-T_b)L_{U_\alpha}=0$ except at countably many indices, so $a,b$ agree off a countable set. Applying Lemma~\ref{lem:fibres} to $d(a)=T_a|_{Z_0}$ gives the contradiction.
\end{proof}

\section{The SHAI property for Bochner spaces}\label{sec:fibres}

\subsection{Decompositions in the outer and inner variables}
Let $\Omega=\{-1,1\}^{\N}$ with product probability, and set
$E=L_p(\Omega;X)$, $1\le p<\infty$. This is isometric to
$L_p((0,1);X)$. Let $\mathcal F_n$ be generated by the first $n$
coordinates, let $\mathcal E_n$ be conditional expectation onto
$\mathcal F_n$, and set
\[
 D_0=\mathcal E_0,\qquad D_n=\mathcal E_n-\mathcal E_{n-1}
 \quad(n\ge1).
\]
Here $\mathcal E_0f=\int_\Omega f$ is regarded as a constant function.
These expectations are bounded on every Bochner $L_p$ under
consideration; they can be defined by integrating out the unused
coordinates and extending from simple functions. No vector-valued
Radon--Nikod\'ym assumption is needed.

To apply the decomposition theorem to the dyadic differences, we need copies of $E$ supported on selected levels. Keeping only an infinite sequence of bits provides the required embeddings.

\begin{lemma}\label{bits}
Let $A=\{n_1<n_2<\cdots\}\subseteq\N$ be infinite, and define
\[
 (J_A f)(\omega)=f(\omega_{n_1},\omega_{n_2},\ldots).
\]
The map $J_A:E\to E$ is an isometry and has a contractive left inverse $L_A:E\to E$ satisfying
\[
 L_AJ_A=I_E,\qquad D_nJ_A=0\quad(n\notin A\cup\{0\}).
\]
In particular, $\|L_A\|=1$ if $E\ne\{0\}$.
Consequently, if the projection
$P_{\{0\}\cup A}=D_0+\sum_{n\in A}D_n$ is bounded and defined by
the Schauder decomposition, then
$L_AP_{\{0\}\cup A}J_A=I_E$.
\end{lemma}
\begin{proof}
The selected coordinates have the same product distribution as the
original coordinates, so $J_A$ is isometric. Conditional expectation
$C_A$ onto the sigma-algebra generated by the selected coordinates is
a contraction with range $J_AE$. Thus $L_A=J_A^{-1}C_A$ is a
contractive left inverse, with norm one when $E\ne\{0\}$. For a cylinder function $f$,
\[
 \mathcal E_nJ_Af=J_A\mathcal E_{k(n)}f,
 \qquad k(n)=|A\cap\{1,\ldots,n\}|.
\]
This identity extends to all of $E$ by density and contractivity.
For $n\ge1$ with $n\notin A$, $k(n)=k(n-1)$, proving the assertion about $D_n$.
Finally $\mathcal E_nf\to f$ in $L_p$ by density of cylinder
functions, so the last conclusion follows from the decomposition.
\end{proof}

The UMD hypothesis makes the dyadic differences unconditional in $L_p(X)$. The preceding embeddings can then be used for almost disjoint families of levels.

\begin{theorem}\label{umdnew}
If $X$ is separable, UMD, and has SHAI, then $L_p(X)$ has SHAI for $1<p<\infty$.
\end{theorem}
\begin{proof}
By the UMD inequality \cite{HNVW}, the spaces $D_nL_p(X)$ form an unconditional Schauder decomposition of $L_p(X)$. The constant block is $X$ and the $n$th difference, $n\ge1$, consists of $\omega_n g(\omega_1,\ldots,\omega_{n-1})$. Its range is a finite sum of copies of $X$ and has SHAI. The branches of the binary tree, with nodes enumerated by natural numbers, give continuum many infinite sets with pairwise finite intersection. Adding the constant level to every branch preserves this property. Lemma~\ref{bits} and Theorem~\ref{criterion-no-lower} apply.
\end{proof}

We now decompose the space of values $X$. Its coordinate projections act pointwise on $L_p(X)$, allowing us to apply Theorem~\ref{criterion-no-lower} to the blocks $L_p(X_n)$.

\begin{corollary}
\label{fibre-no-lower}
Let $X\ne\{0\}$, $|\B(X)|=\cc$, and $1\le p<\infty$.
Suppose $X$ has an unconditional Schauder decomposition $(X_n)$
and an almost disjoint family $(A_\alpha)_{\alpha\in\Gamma}$,
$|\Gamma|=\cc$. Write $Q_A$ for the coordinate projection associated with $A$. Suppose that for each $\alpha\in\Gamma$ there are $U_\alpha,V_\alpha\in\B(X)$ such that
\[
 V_\alpha Q_{A_\alpha}U_\alpha=I_X .
\]
If each nonzero $L_p(X_n)$ has SHAI, then $L_p(X)$ has SHAI.

In particular, if the $X_n$ are finite dimensional, the conclusion
holds for every $1<p<\infty$, and also for $p=1$ using the scalar
$L_1$ result of Corollary~\ref{thm:main}.
\end{corollary}
\begin{proof}
The pointwise projections on $L_p(X)$ form an unconditional
Schauder decomposition with blocks $L_p(X_n)$. Strong convergence
of the finite projections follows by dominated convergence, and
the unconditional bounds are inherited pointwise from $X$.
For $T\in\B(X)$ set $(\widetilde T f)(t)=T(f(t))$. Then
\[
 \widetilde V_\alpha\,\widetilde Q_{A_\alpha}\,\widetilde U_\alpha=I_{L_p(X)},
 \qquad |\B(L_p(X))|=\cc,
\]
where the cardinality equality follows from Proposition~\ref{operator-cardinality}. Apply Theorem~\ref{criterion-no-lower}. If $0<d_n=\dim X_n<\infty$, then $L_p(X_n)\simeq\ell_p^{\,d_n}(L_p)$ has SHAI by scalar SHAI and finite-sum permanence.
\end{proof}

For sequence spaces we use coordinate projections, and for $L_r$ we use the inner Haar projections. Both applications allow the outer exponent $p=1$.

\begin{corollary}\label{class}
Fix $1\le p<\infty$ and let $Z$ be separable. If $L_p(Z)$ has SHAI, then so do
\[
 L_p(\ell_s(Z))\quad(1\le s<\infty),\qquad L_p(c_0(Z)).
\]
In particular, $L_p(\ell_s)$ $(1\le s<\infty)$, $L_p(c_0)$ and $L_p(L_r)$ $(1<r<\infty)$ have SHAI. If $Z$ has SHAI, then so does $\ell_p(Z)$.
\end{corollary}
\begin{proof}
For sequence-valued fibres use the coordinate decomposition. Each infinite set of coordinates retains an isometric complemented copy of the fibre. Apply Corollary~\ref{fibre-no-lower}, or directly Theorem~\ref{criterion-no-lower} for $\ell_p(Z)$. For $1<r<\infty$ use the Haar levels in the inner variable, where they form an unconditional decomposition of $L_r$. Lemma~\ref{bits}, applied on the inner probability space, gives the identity factorizations. For each finite-dimensional level $F$, the outer space $L_p(F)$ is isomorphic to a finite sum of scalar $L_p$ spaces. These have SHAI by \cite[Corollary~1.6]{JPS} for $1<p<\infty$ and by Corollary~\ref{thm:main} for $p=1$. Thus Corollary~\ref{fibre-no-lower} applies throughout $1\le p<\infty$.
\end{proof}

For a space of compact operators, the columns play the role of coordinates. Reindexing columns also gives the required factorizations in the Schatten classes.

\begin{corollary}
Fix $1\le p<\infty$. If $Z$ is separable and $L_p(Z)$ has SHAI, then the following spaces have SHAI:
\[
 L_p(\K(c_0,Z)),\qquad L_p(\K(\ell_q,Z))\quad(1<q<\infty).
\]
Also, $L_p(S_r(\ell_2))$ has SHAI for $1\le r\le\infty$, with $S_\infty(\ell_2)=\K(\ell_2)$.
\end{corollary}
\begin{proof}
Let $F=c_0$ or $F=\ell_q$ with $1<q<\infty$, and use the column projections $T\mapsto TP_A$ on $\K(F,Z)$, where $P_A$ selects input coordinates. Since the basis of $F$ is shrinking, the initial column truncations converge in norm on compact operators, by uniform convergence of $P_n^*$ on the compact closure of $T^*$ of the unit ball. Each column is a copy of $Z$. For infinite $A$ choose an isometry $J:F\to F_A$ and put $R=J^{-1}P_A$. For $\mathcal P_A(T)=TP_A$ we have $(\mathcal P_A(TR))J=T(RP_AJ)=T$. For the Schatten norm the ideal inequality bounds every column projection and density of finite-rank operators gives convergence, first for rank-one operators and then by approximation. Each column is now $\ell_2$, covered by Corollary~\ref{class}.
\end{proof}

When the outer exponent agrees with the exponent of the sequence sum, subdivision of the integration interval lets the summands have different spaces of values.

\begin{corollary}
Let $1\le p<\infty$ and let $(X_n)_{n\ge1}$ be separable Banach spaces. If $L_p(X_n)$ has SHAI for every $n$, then so does
\[
 L_p\Big(\Big(\bigoplus_{n=1}^\infty X_n\Big)_{\ell_p}\Big).
\]
\end{corollary}
\begin{proof}
Put $E_n=L_p(X_n)$. By Tonelli's theorem and a countable partition of the interval in each row, we have the isometric identifications
\[
 L_p\Big(\Big(\bigoplus_n X_n\Big)_{\ell_p}\Big)
 \simeq \Big(\bigoplus_n E_n\Big)_{\ell_p}
 \simeq \Big(\bigoplus_{k\ge1}F_k\Big)_{\ell_p},
 \qquad F_k=\Big(\bigoplus_{n=1}^k E_n\Big)_{\ell_p}.
\]
Each $F_k$ has SHAI by finite-sum permanence. Every infinite set of columns contains infinitely many copies of each $E_n$, since row $n$ occurs for every $k\ge n$. Reindexing each row gives a complemented isometric copy of the whole space. Apply Theorem~\ref{criterion-no-lower}.
\end{proof}

Another application is $L_p(R_\alpha^s)$ for $1<s<\infty$ and $\alpha<\omega_1$, where $R_\alpha^s$ denotes the Bourgain--Rosenthal--Schechtman space. For infinite $\alpha$, Konstantos and Motakis constructed an unconditional finite-dimensional decomposition of its mean-zero hyperplane \cite[Theorem~4.17]{KM}. For this decomposition Konstantos proved that continuum many almost disjoint coordinate spans contain complemented copies of the hyperplane \cite[Theorem~5.5]{Konstantos}. Applying Corollary~\ref{fibre-no-lower} to these blocks gives the Bochner-space conclusion for the hyperplane. Adjoining the constants in the fibre gives a finite direct sum with scalar $L_p$. For finite $\alpha$ the fibre is finite dimensional. The real decompositions and their bounded factorizations extend by complexification.

\subsection{Approximation and complemented copies of \texorpdfstring{$c_0(X)$}{c0(X)}}
Fix $1\le p<\infty$. Suppose $X\ne\{0\}$ is separable and there are bounded maps $J:c_0(X)\to X$, $R:X\to c_0(X)$ with $RJ=I$. If uniformly bounded $Q_n:X\to X$ converge strongly to the identity, and each range lies in a complemented $F_n\subset X$ for which $L_p(F_n)$ has SHAI, then $L_p(X)$ has SHAI. Indeed, if $P_n$ projects onto $F_n$, then $\widetilde Q_n=\widetilde P_n\widetilde Q_n$. A singular full quotient $\Phi$ kills $\widetilde P_n$ by Lemma~\ref{lem:corner} when $F_n\ne\{0\}$, and hence kills $\widetilde Q_n$ in all cases. For $a\in\ell_\infty$ put $A_ax=J((a_n(x-Q_nx))_n)$. With $\pi_n$ denoting the coordinate maps we have
\[
 \widetilde{\pi_nR}\,\widetilde A_a=a_n(I-\widetilde Q_n).
\]
For fixed $y\ne0$, the map $a\mapsto\Phi(\widetilde A_a)y$ is bounded below by $\|y\|/(\|\Phi\|\|R\|)$ on the unit sphere of $\ell_\infty$. This contradicts Lemma~\ref{small-target-weakcompact}.

For example, $L_p(C(I';Z))$ has SHAI for $I'=[0,1]$ whenever $Z$ is separable and $L_p(Z)$ has SHAI. Piecewise linear interpolation on dyadic grids gives the $Q_n$, whose ranges are finite powers of $Z$. To embed $c_0(C(I';Z))$ complementably in $C(I';Z)$, place each function on the middle third of a disjoint interval tending to zero, and interpolate linearly to zero at its endpoints. On restriction to each middle third subtract the value at the common accumulation point. This gives a bounded left inverse by uniform continuity. The same argument applies if $Z$ has the bounded approximation property, by composing interpolation with finite-rank bounded approximants on $Z$; the resulting finite-dimensional ranges need only scalar $L_p$ to have SHAI. Coordinate truncation gives the analogous conclusion for $c_0(Z)$.
For $1<p<\infty$, conditional expectations in the outer variable supply approximating projections with ranges isomorphic to finite sums of $X$. This permits a version for spaces $X$ that contain a complemented copy of $c_0(X)$.

\begin{theorem}\label{maximal-packing}
Let $X\ne\{0\}$ be a SHAI space. Suppose $X$ is separable or, more generally, $|\B(X)|=\cc$. If there are bounded operators
\[
 J:c_0(X)\longrightarrow X,\qquad R:X\longrightarrow c_0(X),
 \qquad RJ=I_{c_0(X)},
\]
then $L_p((0,1);X)$ has SHAI for every $1<p<\infty$. No approximation property of $X$ is required.
\end{theorem}
\begin{proof}
Set $E=L_p((0,1);X)$. The outer dyadic conditional expectation $\mathcal E_n$ satisfies $\mathcal E_n^2=\mathcal E_n$ and $\mathcal E_nE\simeq\ell_p^{\,2^n}(X)$. This range has SHAI by finite-sum permanence. Hence for any singular full quotient $\Phi:\B(E)\to\B(Y)$, Lemma~\ref{lem:corner} gives $\Phi(\mathcal E_n)=0$ for all $n$.

For each $f\in E$, one has $\mathcal E_nf(t)\to f(t)$
in $X$ for almost every $t$. This is convergence of the
martingale of conditional expectations of a fixed Bochner
function and holds for every Banach value space; no RNP
assumption is needed. Moreover, with $p'=p/(p-1)$,
\begin{equation}\label{maximal-error-bound}
 \left\|\sup_n\|f-\mathcal E_nf\|_X\right\|_{L_p}
 \le(1+p')\|f\|_E.
\end{equation}
Indeed, $\|\mathcal E_nf(t)\|_X\le
\mathcal E_n(\|f\|_X)(t)$, and scalar Doob's inequality
gives the bound. For these martingale estimates see
\cite[Corollary 1.13 and Theorem 1.14]{PisierIHP}.

For $a=(a_n)\in\ell_\infty$ define
\[
 (T_af)(t)=\bigl(a_n(f(t)-\mathcal E_nf(t))\bigr)_n.
\]
Almost-everywhere convergence shows that the values lie
in $c_0(X)$. Finite coordinate truncations are strongly
measurable and converge pointwise in $c_0(X)$, so $T_af$
is Bochner measurable. By \eqref{maximal-error-bound},
\[
 T_a:E\to L_p((0,1);c_0(X)),\qquad
 \|T_a\|\le(1+p')\|a\|_\infty.
\]
Compose pointwise with $J$ to obtain $A_a\in\B(E)$.
Put $R_n=\pi_nR$ and let $\widetilde R_n$ act pointwise
on $E$. Then
\[
 \widetilde R_n A_a=a_n(I_E-\mathcal E_n),\qquad
 \sup_n\|\widetilde R_n\|\le\|R\|,
 \qquad \|A_a\|\le\|J\|(1+p')\|a\|_\infty.
\]
For $0\ne y\in Y$, the linear map
$F(a)=\Phi(A_a)y$ therefore satisfies
\[
 \frac{\|y\|}{\|\Phi\|\|R\|}\|a\|_\infty
 \le\|F(a)\|
 \le\|\Phi\|\|J\|(1+p')\|y\|\|a\|_\infty.
\]
In both cases $|\B(Y)|\le|\B(E)|=\cc$ by Proposition~\ref{operator-cardinality}, since a nonzero separable $X$ has $|\B(X)|=\cc$. Thus Lemma~\ref{small-target-weakcompact} excludes the resulting embedding of $\ell_\infty$ into $Y$.
\end{proof}

\subsection{Targets and kernels of surjective homomorphisms}\label{sec:quotients}
Conditional expectations onto almost disjoint sets of bits restrict the density of $Y$ whenever a surjection from $\B(L_p(X))$ onto $\B(Y)$ has nonzero kernel.

\begin{proposition}\label{target-density}
Let $1\le p<\infty$ and let $X\ne\{0\}$ have SHAI. Every singular full quotient $\Phi:\B(L_p((0,1);X))\to\B(Y)$ satisfies
\[
 \operatorname{dens}Y\ge\cc,\qquad
 \operatorname{dens}Y=\cc\quad\text{if $X$ is separable}.
\]
In particular, every surjective algebra homomorphism onto $\B(Y)$ with $Y\ne0$ separable is injective.
\end{proposition}
\begin{proof}
Use the product space $\Omega=\{-1,1\}^{\N}$ and conditional
expectations $C_A$ onto the coordinates in $A\subseteq\N$.
They are contractive projections and $C_AC_B=C_{A\cap B}$.
If $F$ is finite, $C_FE$ is isomorphic to a finite direct sum of $X$,
so $\Phi(C_F)=0$ by Lemma~\ref{lem:corner} and finite-sum stability.
If $A$ is infinite, Lemma~\ref{bits} gives
$C_A=J_AL_A$ and $L_AJ_A=I_E$, and hence $\Phi(C_A)\ne0$.

For a continuum-sized almost disjoint family $(A_\alpha)$, put
$e_\alpha=\Phi(C_{A_\alpha})$. These are nonzero idempotents of
norm at most $\|\Phi\|$, and $e_\alpha e_\beta=0$ when
$\alpha\ne\beta$. Choose unit vectors $z_\alpha\in e_\alpha Y$.
Then
\[
 1=\|e_\alpha(z_\alpha-z_\beta)\|
 \le\|\Phi\|\,\|z_\alpha-z_\beta\|.
\]
Thus $\operatorname{dens}Y\ge\cc$. If $X$ is separable, so is $E$. For $0\ne g\in Y^*$, the injection $y\mapsto y\otimes g$ gives
\[
 \operatorname{dens}Y\le |Y|\le|\B(Y)|\le|\B(E)|\le\cc .
\]
\end{proof}

\paragraph{Locality and compact-valued fields.}
Let $X$ be nonzero and separable, $1\le p<\infty$, $E=L_p((0,1);X)$,
and let $\Phi:\op(E)\to\op(Y)$ be a surjective algebra homomorphism
with $Y\ne\{0\}$. Use the multiplication projections $M_A$ of
Proposition~\ref{normal}.
For countable measurable partitions $(A_i)$ and $(B_j)$, strong countable additivity gives
\[
 \Phi(T)=0\quad\Longleftrightarrow\quad
 \Phi(M_{A_i}TM_{B_j})=0\quad\text{for all }i,j.
\]
For the reverse implication, sum first over $i$ and then over $j$ on each $y\in Y$. In particular, if $X$ is separable and has the approximation property, a singular full quotient kills every multiplier by an essentially bounded, strong-operator measurable compact-valued field $a(t)$. To see this choose a countable family of finite-rank $S_j$ dense in the strong topology on each integer norm ball of the finite-rank operators. Such a family exists by evaluation on a dense sequence in $X$. Bounded strong approximation is uniform on compact sets, so the approximation property gives $\inf_j\|(I-S_j)a(t)\|=0$. On each measurable piece choose the first $j$ giving error below $\varepsilon$. The constant multiplier by $S_j$ factors through a finite sum of scalar $L_p$ spaces complemented in $L_p(X)$ (use a projection onto its finite-dimensional range). Hence the piecewise multiplier by $S_ja(t)$ is killed by locality. Its norm distance from $M_a$ is at most $\varepsilon$. The same proof works for almost everywhere finite-rank fields without the approximation property, by projecting onto each individual range.

\section{Embeddings and operator algebras at the inner \texorpdfstring{$L_1$}{L1} endpoint}\label{sec:endpoint}
\subsection{Complemented embeddings and representations}
We use the notation $E=L_p(L_1)$ and $W=\ell_p(L_1)$. For $1<p<\infty$, the following estimate rules out a complemented embedding of $E$ into $W$ and answers Problem~\ref{problem:mixed}.

\begin{theorem}\label{nonembed}
Let $1<p<\infty$ and $n\ge1$. Put $Z_n=L_p(I;\ell_1^n)$ and $W=\ell_p(L_1)$. The identity on $Z_n$ factors through $W$ if and only if $p=2$. In that case
\[
 \min\bigl\{\|A\|\|B\|: B\in\op(Z_n,W),\ A\in\op(W,Z_n),\ AB=I_{Z_n}\bigr\}
 =\sqrt n .
\]
Consequently $L_p(L_1)$ does not embed as a complemented subspace of $W$ for any $1<p<\infty$. In particular, $L_p(L_1)\not\simeq W$.
\end{theorem}
\begin{proof}
We first record the disjoint-row estimate used in both directions of the argument. Suppose $UV=I_G$ factors through $D=(\bigoplus_i D_i)_{\ell_q}$, where $1<q<\infty$, $V:G\to D$ and $U:D\to G$. Let $Q_m$ retain the first $m$ rows, and suppose $UQ_mV$ is compact for every $m$. Given $N$ weakly null sequences $(x_{j,k})_{k\ge1}$ in the unit ball of $G$ and $\varepsilon>0$, we can choose $k_1<\cdots<k_N$ such that
\[
 \Big\|\sum_{j=1}^N x_{j,k_j}\Big\|
 \le \varepsilon+\|U\|\|V\|N^{1/q}.
\]
Indeed, starting with $m_0=0$, choose $k_j>k_{j-1}$ (with $k_0=0$) and then $m_j>m_{j-1}$ so that, for $x_j=x_{j,k_j}$,
\[
 \|UQ_{m_{j-1}}Vx_j\|<\frac{\varepsilon}{2N},\qquad
 \|U\|\|(I-Q_{m_j})Vx_j\|<\frac{\varepsilon}{2N}.
\]
The first choice uses compactness and the second uses norm convergence of the row truncations. The vectors $z_j=(Q_{m_j}-Q_{m_{j-1}})Vx_j$ have disjoint rows, $\|z_j\|\le\|V\|$ and $\|Uz_j-x_j\|<\varepsilon/N$. Summing gives the estimate.

Now suppose $AB=I_{Z_n}$ factors through $W$. Each $AQ_mB$ is compact. Indeed, $Z_n$ is reflexive, so $Q_mB$ maps its unit ball into a relatively weakly compact subset of a finite sum of $L_1$ spaces. The restriction of $A$ to this sum is weakly compact and hence completely continuous by the Dunford--Pettis property.

The first coordinate of $Z_n$ supplies a contractively complemented copy of scalar $L_p$. Compressing $A,B$ to this coordinate gives $A_0B_0=I_{L_p}$ with $A_0Q_mB_0$ compact. If $p>2$, apply the disjoint-row estimate to this factorization with $q=p$. If $p<2$, apply it to $B_0^*A_0^*=I_{L_{p'}}$ through $W^*=\ell_{p'}(L_\infty)$ with $q=p'=p/(p-1)$. In the latter case the row projections are $Q_m^*$ and $B_0^*Q_m^*A_0^*=(A_0Q_mB_0)^*$ is compact. In either case $q>2$. Take $x_{j,k}=r_k$ for all $j$, where the Rademacher functions are weakly null in $L_q$ by density of dyadic step functions in $L_{q'}$. For every $N$ the estimate with $\varepsilon=1$ and orthogonality in $L_2$ give
\[
 \sqrt N=\Big\|\sum_{j=1}^N r_{k_j}\Big\|_2
 \le\Big\|\sum_{j=1}^N r_{k_j}\Big\|_q
 \le 1+\|A_0\|\|B_0\|N^{1/q}.
\]
Letting $N\to\infty$ excludes both $p>2$ and $p<2$.

For $p=2$, apply the same estimate to $AB=I_{Z_n}$ with $N=n$ and $x_{j,k}(t)=r_k(t)e_j$. Each sequence is weakly null, and $\|\sum_{j=1}^n r_{k_j}(t)e_j\|_1=n$ pointwise. Thus $n\le\varepsilon+\sqrt n\,\|A\|\|B\|$ for every $\varepsilon>0$, giving $\|A\|\|B\|\ge\sqrt n$. Conversely, the coordinate identity $D:Z_n\to L_2(I;\ell_2^n)$ satisfies
$\|D\|\le1$ and $\|D^{-1}\|\le\sqrt n$ by the corresponding
inequalities on $\mathbb F^n$. Fix a surjective linear isometry
$U:L_2(I;\ell_2^n)\to\ell_2$. The maps
$J(a_k)=(a_k\one)_k$ and $R(f_k)=(\int_I f_k)_k$ are contractions
between $\ell_2$ and $W$ with $RJ=I_{\ell_2}$. Taking $B=JUD$ and
$A=D^{-1}U^{-1}R$ attains the lower bound.

Partition the inner interval into $n$ sets $I_1,\ldots,I_n$ of equal
length. The map $(a_j)\mapsto\sum_j a_j\mathbf1_{I_j}/|I_j|$ embeds
$\ell_1^n$ isometrically in $L_1(I)$, with contractive left inverse
$u\mapsto(\int_{I_j}u)_j$. Acting pointwise in the outer variable
gives contractions $J_n:Z_n\to E$ and $R_n:E\to Z_n$ with
$R_nJ_n=I_{Z_n}$. If $J:E\to W$ and $R:W\to E$ were bounded with $RJ=I_E$, then for every $n$,
\[
 (R_nR)(JJ_n)=I_{Z_n},\qquad
 \|R_nR\|\|JJ_n\|\le\|R\|\|J\|.
\]
For $p\ne2$ even $n=1$ is impossible. For $p=2$ the lower bound $\sqrt n$ contradicts this uniform estimate.
\end{proof}

A representation of $\B(E)$ will give maps $E\to Y\to E^{**}$ whose
composition is the canonical embedding. To recover $E$ from that
composition, we use the absolutely continuous part of a measure on
the product interval.

\begin{lemma}\label{lem:endpoint-bidual}
For $1\le p<\infty$ there is a contraction $P:E^{**}\to E$ such that
$P\iota_E=I_E$, where $\iota_E:E\to E^{**}$ is the canonical embedding.
\end{lemma}
\begin{proof}
Put $K=[0,1]^2$ and write $m$ for Lebesgue measure on $[0,1]$.
Each $\varphi\in C(K)$ induces the linear functional
$\lambda_\varphi(f)=\int_K f\varphi\,d(m\otimes m)$ on $E$.
Its norm is at most $\|\varphi\|_\infty$. Riesz representation
therefore associates to $z\in E^{**}$ a finite measure $\nu_z$ on $K$
such that
\[
 z(\lambda_\varphi)=\int_K\varphi\,d\nu_z,
 \qquad |\nu_z|(K)\le\|z\|.
\]
Let $\sigma_z(A)=|\nu_z|(A\times[0,1])$ be the first marginal of
its variation. For $1<p<\infty$ write $p'=p/(p-1)$.
If $a\in C([0,1])$ is nonnegative and $b\in C(K)$ has
$\|b\|_\infty\le1$, then
$\|\lambda_{a b}\|\le\|a\|_{L_{p'}}$, with $a$ acting in the first
variable. Taking the supremum over $b$, the variation formula gives
\[
 \int a\,d\sigma_z
   =\sup_{\|b\|_\infty\le1}\left|\int_K a b\,d\nu_z\right|
   \le\|z\|\,\|a\|_{L_{p'}} .
\]
By density and $L_{p'}$ duality, $\sigma_z=g_z\,dm$ with
$g_z\ge0$ and $\|g_z\|_p\le\|z\|$.

Let $f_z$ be the density of the absolutely continuous part of
$\nu_z$ with respect to $m\otimes m$. For each Borel set
$A\subseteq[0,1]$,
\[
 \int_A\!\int_I |f_z(t,h)|\,dh\,dt
 \le |\nu_z|(A\times[0,1])=\sigma_z(A).
\]
For $p>1$ this implies $\|f_z(t,\cdot)\|_1\le g_z(t)$ almost
everywhere and hence $\|f_z\|_E\le\|z\|$. For $p=1$, taking
$A=[0,1]$ gives the same bound directly. In both cases Fubini's
theorem supplies a strongly measurable $L_1(I)$-valued representative.
Uniqueness of Lebesgue decomposition makes $P:z\mapsto f_z$ linear.
If $z=\iota_E f$, its measure is $f\,d(m\otimes m)$, so $P\iota_E f=f$.
\end{proof}

On the product of two copies of the underlying probability space,
multiplication by $f\in E$ and evaluation against $g\in E^*$ give
operators whose product is $g(f)I_E$. Applying a representation to
these products yields the maps to which Lemma~\ref{lem:endpoint-bidual}
applies.

\begin{theorem}\label{copy}
Let $1\le p<\infty$, $Y\ne0$, and let $\Phi:\B(E)\to\B(Y)$ be a bounded unital algebra homomorphism. There are bounded operators
\[
 J:E\to Y,\qquad R:Y\to E,\qquad RJ=I_E,\qquad \|J\|\|R\|\le\|\Phi\|^2 .
\]
\end{theorem}
\begin{proof}
Identify each interval with its probability square. Write the duplicated outer variables as $(v,t)$ and the inner ones as $(k,h)$. For $f\in E$ insert $B_fu=u(v,k)f(t,h)$; Fubini gives $\|B_f\|=\|f\|$. For $g\in E^*$ define $A_g$ on rectangle functions by applying $g$ in $(t,h)$ and retaining $(v,k)$. At fixed $v$, testing the result against $\theta(k)$ with $\|\theta\|_\infty\le1$ gives
\[
 \left|g\!\left(\int\theta(k)w(v,\cdot,k,\cdot)\,dk\right)\right|
 \le \|g\|\|w(v,\cdot,\cdot,\cdot)\|_{L_p(t;L_1(k,h))}.
\]
Taking the supremum and integrating in $v$ gives $\|A_g\|\le\|g\|$ by density, and $A_gB_f=g(f)I_E$. Choose $y\in Y$, $y^*\in Y^*$ with $\|y\|=\|y^*\|=y^*(y)=1$. For $Jf=\Phi(B_f)y$ and $(Hz)(g)=y^*(\Phi(A_g)z)$ we obtain
\[
 (HJf)(g)=y^*(\Phi(A_gB_f)y)=g(f),\qquad
 \max\{\|J\|,\|H\|\}\le\|\Phi\|.
\]
With $P$ as in Lemma~\ref{lem:endpoint-bidual}, $R=PH$ satisfies $RJ=P\iota_E=I_E$ and $\|R\|\le\|\Phi\|$.
\end{proof}

For a nonzero homomorphism into $\B(W)$, the image of $I_E$ would
select a complemented subspace of $W$ carrying a unital representation.
Theorems~\ref{nonembed} and~\ref{copy} exclude this possibility.

\begin{corollary}\label{cor:endpoint-zero}
For $1<p<\infty$, every bounded algebra homomorphism
$\pi:\B(E)\to\B(W)$ is zero. In particular, no algebra homomorphism
from $\B(E)$ onto $\B(W)$ exists.
\end{corollary}
\begin{proof}
If $\pi\ne0$, then $Q=\pi(I_E)$ is a nonzero projection on $W$.
Restriction to $QW$ gives a bounded unital homomorphism
$\B(E)\to\B(QW)$. Theorem~\ref{copy} would provide a complemented
copy of $E$ in $QW$, hence in $W$, contrary to Theorem~\ref{nonembed}.
Every surjective algebra homomorphism onto $\B(W)$ is continuous
by Section~\ref{sec:preliminaries}.
\end{proof}

The corollary settles the representation question for this particular
target. Whether $E$ has SHAI for $1<p<\infty$ remains open.

\subsection{Factorization ideals and a distance formula for multipliers}
\label{sec:endpoint-restrictions}
Averaging separately in the outer and inner variables gives
complemented copies of $W$ and $L_p(\ell_1)$ in $E$. Their SHAI
property places both associated factorization ideals in the kernel
of every singular full quotient for $1<p<\infty$.

\begin{proposition}
Let $1<p<\infty$, $V=L_p(\ell_1)$, and for $D\in\{V,W\}$ put
\[
 \mathcal J_D=\overline{\operatorname{span}}\{AB:B\in\B(E,D),\ A\in\B(D,E)\}.
\]
Then $\mathcal J_W\not\subseteq\mathcal J_V$ and $\mathcal J_V\not\subseteq\mathcal J_W$. Every singular full quotient $\Phi$ of $\B(E)$ satisfies $\mathcal J_W+\mathcal J_V\subseteq\ker\Phi$.
\end{proposition}
\begin{proof}
Averaging on a countably infinite partition into intervals of positive length in the outer or inner variable gives contractive projections $P_W,P_V$ with the indicated ranges. Both ranges have SHAI by Corollary~\ref{class} and the scalar $L_1$ theorem. Hence $\Phi(P_D)=0$ for $D=V,W$ by Lemma~\ref{lem:corner}. Write $P_D=J_DR_D$ with $R_DJ_D=I_D$. Every $AB$ factoring through $D$ satisfies $AB=(AR_D)P_D(J_DB)$, so $\mathcal J_D\subseteq\ker\Phi$ by continuity. If $P_V$ were within distance less than one of a finite sum of $W$-factorizations, compression to its range and inversion would factor $I_V$ through a finite power of $W$, which is isomorphic to $W$. All $Z_n$ are contractively complemented in $V$, contradicting Theorem~\ref{nonembed}.

Conversely let $U:L_1\to V$. In each coordinate the operator $f\mapsto (Uf)_k$ has an essentially bounded $L_p$-valued density $b_k(s)$, by reflexivity of $L_p$. For each $m$ the joint density $(b_k(s))_{k\le m}$ has norm at most $\|U\|$ in $L_p(\ell_1^m)$ almost everywhere, by testing the integrals on measurable sets against a countable norming family. Outside a single null set the bound holds for every $m$. Monotone convergence in the outer variable gives $\|(b_k(s))_{k\ge1}\|_V\le\|U\|$, and dominated convergence gives convergence of its coordinate truncations in $V$. Their limit $b(s)$ is strongly measurable and represents $U$ coordinatewise. For a simple $V$-valued $b_0$, weak-star convergence of the Rademacher functions in $L_\infty(I)$ gives $\int r_j b_0\to0$ in $V$. Since $\|\int r_j(b-b_0)\|\le\|b-b_0\|_{L_1(I;V)}$, we obtain $\|Ur_j\|\to0$. Insert these Rademacher functions as outer constants in $E$. Then $\|Tr_j\|\to0$ for every $T\in\mathcal J_V$, while $P_Wr_j=r_j$ and $\|r_j\|=1$. Since both projections are contractive,
\[
 \operatorname{dist}(P_W,\mathcal J_V)=\operatorname{dist}(P_V,\mathcal J_W)=1 .
\]
\end{proof}

Call $A:L_1(I)\to L_1(I)$ \emph{representable} if
$Au=\int_I u(s)b(s)\,ds$ for an essentially bounded Bochner
$L_1(I)$-valued function $b$. Write $\mathcal R$ for these operators.
For a single operator on $L_1$, the decomposition into representable
and singular parts is classical \cite[Remark~2.4]{Liu}.
To obtain the distance formula in Proposition~\ref{prop:fibre-distance},
we choose these parts measurably in the outer variable and compute
the singular variation retained by each outer compression.
We use the compact interval $[0,1]$ for output measures, with Lebesgue
measure at both endpoints equal to zero.

\begin{lemma}\label{lem:singular-compression}
Let $1<p<\infty$. Suppose $k(t,s;dv)$ is a weak-star measurable,
essentially bounded family of finite measures such that
\[
 (A(t)u)(v)\,dv=\int_I u(s)k(t,s;dv)\,ds
\]
for almost every $t$ and every $u\in L_1(I)$. Write
$d(t,s)$ for the variation norm of the singular part of $k(t,s;dv)$
relative to $dv$. For an interval $H\subset I$ of length $h>0$ put
\[
 J_Hu(t,s)=h^{-1/p}\mathbf1_H(t)u(s),\qquad
 R_Hf(t,v)=h^{-1/p'}\mathbf1_H(t)f(t,v).
\]
Then $J_H:L_1(I)\to E$ and $R_H:E\to L_1(I^2)$ are contractions.
For almost every input point $s$, the singular part of the measure
column of $R_HM_AJ_H$ on the output square has variation norm
\[
 h^{-1}\int_H d(t,s)\,dt.
\]
\end{lemma}
\begin{proof}
The norm bounds follow from the definitions and H\"older's inequality.
Form the measure $\nu(dt,ds,dv)=dt\,ds\,k(t,s;dv)$. Its variation
is $dt\,ds\,|k(t,s;\cdot)|(dv)$. Indeed, this positive measure
dominates $|\nu|$; the Radon--Nikod\'ym derivative of $\nu$ relative
to it is the polar density of $k(t,s;\cdot)$ for almost every
$(t,s)$, by testing against a countable dense set of continuous
functions of $v$. Its modulus is therefore one almost everywhere for
the dominating measure.

Decompose $\nu$ relative to $dt\,ds\,dv$. Choose a product-null
Borel carrier $N$ for its singular part, and denote the density of
the remaining part by $b(t,s,v)$. Testing on a countable determining
family again shows that, for almost every $(t,s)$,
\[
 k(t,s;dv)=b(t,s,v)\,dv+k^\perp(t,s;dv),\qquad
 k^\perp(t,s;dv)=\mathbf1_{N_{t,s}}(v)k(t,s;dv).
\]
In particular $d(t,s)=|k^\perp(t,s;\cdot)|([0,1])$ is measurable.
The column at $s$ after compression is the measure
$h^{-1}\mathbf1_H(t)\,dt\,k(t,s;dv)$ on $(t,v)$. Its singular
term is carried by $\{(t,v):(t,s,v)\in N\}$, which is null for
almost every $s$ by Fubini's theorem. Its variation is
$h^{-1}\mathbf1_H(t)\,dt\,|k^\perp(t,s;\cdot)|(dv)$ by the same
polar-density identity. Integrating gives the asserted formula.
\end{proof}

Operators factoring through $L_p(\ell_1)$ have absolutely continuous
measure columns after outer compression. Lemma~\ref{lem:singular-compression}
therefore gives a lower bound for the distance to their closed ideal.
Factoring the density part of the kernel gives the matching upper bound.

\begin{proposition}\label{prop:fibre-distance}
Let $1<p<\infty$ and let $A(t)$ be an essentially bounded,
strong-operator measurable field on $L_1(I)$. With $V=L_p(\ell_1)$,
\[
 \operatorname{dist}(M_A,\mathcal J_V)
 =\operatorname*{ess\,sup}_{t}\operatorname{dist}(A(t),\mathcal R).
\]
If $\operatorname{dist}(M_A,\mathcal J_V)=0$, there are $B\in\B(E,V)$ and $C\in\B(V,E)$ such that $M_A=CB$.
\end{proposition}
\begin{proof}
For the dyadic cell $D$ containing $s$ at level $n$, regard
$k_n(t,s)=|D|^{-1}A(t)\mathbf1_D$ as an output measure.
Against each continuous output test it gives the dyadic averages in
$s$ of the corresponding adjoint function. Dyadic differentiation,
the uniform variation bound and a countable dense family of tests
give a jointly weak-star measurable limit $k(t,s)$ almost everywhere.
Testing on dyadic simple inputs, then using density, gives the column
representation of Lemma~\ref{lem:singular-compression}.

The norm of an operator from $L_1(I)$ given by measure columns on
a compact metric space is their essential supremum in variation norm.
Indeed, apply scalar $L_1$ duality to each continuous output test and
take a countable norming family of tests. Use the decomposition
$k=b\,dv+k^\perp$ from the lemma. For almost every $t$, the density
$b(t,s,\cdot)$ is an essentially bounded Bochner $L_1$-valued
function of $s$. Subtracting its operator attains distance
$\operatorname*{ess\,sup}_s d(t,s)$ from $\mathcal R$, since every
representable operator has absolutely continuous columns.

The density part factors through $V$. Let $Q:\ell_1\to L_1$ send
the unit vectors to a dense sequence in the unit sphere of $L_1$.
For every nonzero residual choose the first sequence vector within
$1/2$ of its normalization, subtract the vector multiplied by the
residual norm, and repeat, stopping at zero. Summing the resulting
coefficients defines a Borel map $F:L_1\to\ell_1$ with $QF(x)=x$
and $\|F(x)\|_1\le2\|x\|_1$. Integrating
$u(t,s)F(b(t,s,\cdot))$ in $s$ defines a bounded linear map into
$V$; applying $Q$ pointwise recovers the density part. The norm of
the remaining multiplier is at most
$\operatorname*{ess\,sup}_{t,s}d(t,s)$.

For the reverse bound, take a dyadic interval $H$. Every bounded map
$L_1(I)\to V$ has a Bochner density by the argument for the two ideals
above. Hence for every $V$-factorization $T$, the compression
$R_HTJ_H$ has a Bochner $L_1(I^2)$-valued density and therefore
absolutely continuous measure columns. The same holds for finite sums.
By Lemma~\ref{lem:singular-compression}, the norm distance from each
such compression to $R_HM_AJ_H$ is at least
$\operatorname*{ess\,sup}_s |H|^{-1}\int_H d(t,s)\,dt$. This lower
bound passes to norm limits. There are only countably many dyadic
intervals, and their averages differentiate $d(\cdot,s)$ almost
everywhere for almost every $s$. Taking the supremum of the bounds
over $H$ therefore gives $\operatorname*{ess\,sup}_{t,s}d(t,s)$.
\end{proof}

\subsection{Haar projections and Walsh conditional expectations}
The application of the inner Haar decomposition to $L_p(L_s)$
uses bounded projections onto arbitrary sets of levels. We estimate
their norms as $s$ decreases to one by testing on functions supported
on dyadic cylinders.

Fix $1<p<\infty$. Let $D_j$ be the inner Haar-level differences and suppose $A\subseteq\mathbb N$ and $\mathbb N\setminus A$ are both infinite. Put $P_A=\sum_{j\in A}D_j$ on dyadic polynomials. For $1<s<\infty$,
\[
 \operatorname{dist}\bigl(P_A,\K(L_p(L_s))\bigr)\ge
 \frac18\left\lfloor\frac{s}{s-1}\right\rfloor .
\]
At $s=1$, $P_A$ has no bounded extension to $L_p(L_1)$.
Choose increasing indices $i_0<i_1<\cdots<i_N$ with $i_0\notin A$
and $i_j\in A$ exactly when $j$ is odd. Such indices exist beyond any
given level because $A$ and its complement are infinite. On the inner
bit space put
\[
 f=\omega_{i_0}2^N\mathbf1_{\{\omega_{i_1}=\cdots=\omega_{i_N}=1\}}.
\]
Then $\|f\|_s=2^{N(1-1/s)}$. The sign at $i_0$ puts the constant
part of the indicator at a discarded level. For $1\le j\le N$ let
$c_j=\mathbf1_A(i_j)$, so $c_1=1$, and set $m_0=0$,
$m_j=(m_{j-1}+c_j)/2$. On the shell where $j$ is the first index
with $\omega_{i_j}=-1$, the transformed function has absolute value
$\big|\sum_{k<j}2^{k-1}c_k-2^{j-1}c_j\big|$.
The shell has probability $2^{-j}$, so it contributes
$|c_j-m_{j-1}|/2$ to the $L_1$ norm. This is $1/2$ for $j=1$.
For $j>1$, the preceding weight is $1-c_j$. Since $0\le m_{j-2}\le1$,
the recursion gives $|c_j-m_{j-1}|\ge1/2$. Thus the transformed
$L_1$ norm is at least $N/4$.

At $s=1$ the input norm is one for every $N$, so no bounded extension
exists. For $1<s<\infty$ take $N=\lfloor s/(s-1)\rfloor$, giving
$\|f\|_s\le2$. Repeat the construction on successive disjoint groups
of bits. Each fixed cylinder test pairs to zero with all sufficiently
late copies because of the independent sign at $i_0$. Cylinder density
in $L_{s'}$ and uniform boundedness of the copies give weak convergence
to zero. The constant outer embedding preserves weak convergence, so
every compact operator sends these copies to a norm-null sequence.
Dividing by the input norm gives the asserted lower bound $N/8$.

Conditional expectations onto Walsh frequency subspaces are contractive even at the inner $L_1$ endpoint. We first consider expectations involving both variables.

Identify each interval with the fair bit group. Let $O,N$ denote its outer and inner Walsh frequency spaces over $\mathbb F_2$. For a subspace $H\subset O\oplus N$ write $P_H$ for expectation onto its joint characters. Equivalently $P_H$ is convolution by Haar probability on the annihilator of $H$. Joint translations are isometries of $E$, so $P_H$ is contractive.
The outer and inner frequencies in $H$ determine which of these
projections can survive in a singular full quotient. Their ranges
also constrain how well the generated algebra can approximate a
rank-one projection on the target.

\begin{proposition}\label{walsh}
Put $A=H\cap O$ and $B=\operatorname{pr}_N H$. If both dimensions are infinite, $P_HE$ is isometric to $E$. Otherwise $P_HE$ has SHAI. For a singular full quotient $\Phi$, let $\mathcal D$ be the operator-norm closed algebra generated by all $\Phi(P_H)$ and by the images of multiplication by joint Walsh characters. Every norm-one rank-one projection $P$ on the target satisfies
\[
 \operatorname{dist}(P,\mathcal D)\ge 1/6.
\]
\end{proposition}
\begin{proof}
Lift each $b\in B$ linearly to $(Lb,b)\in H$ and extend $L$ to $N$. Its transpose translates the inner variable by a continuous function of the outer variable; this change preserves the mixed norm and transforms $H$ into $A\oplus B$. The range is therefore $L_p(\widehat A;L_1(\widehat B))$, where the hats denote compact dual groups with Haar probability. Infinite dimension gives the fair countable product; finite dimension gives a finite probability space. This proves the range assertion.

For a finite expression in the generators let $K$ be the finite frequency group generated by its character multiplications. Partition frequency space by membership in the finitely many translated masks $k+H$, $k\in K$, occurring in their orbits, refining further by the fibres of a linear retraction onto $K$. Translation by $K$ now permutes the cells freely. Cell projections are bounded products of affine masks or their complements. Translate a nonempty cell by one of its points. Its required inclusions give a subspace $H_0$; each excluded affine slice inside $H_0$ misses zero. A linear functional zero on the direction of that slice and one on the slice separates it from zero. Intersect their kernels. The cell thus contains a translate of a finite-codimensional subspace of $H_0$. If either dimension parameter of $H_0$ is finite, its translated projection is killed by Lemma~\ref{lem:corner}; the cell is killed as well. Otherwise the subspace retains both infinite dimensions, so the cell projection fixes a contractively complemented copy of $E$. Multiplicativity shows its image contains a complemented copy of $Y$, which is infinite dimensional by Proposition~\ref{target-density}.

On a surviving orbit of cells identify their ranges by the character multiplications. Each finite expression acts there as a finite scalar matrix on copies of one infinite-dimensional space: masks are diagonal and translations permute the copies. Therefore every nonzero Riesz projection of that expression has infinite rank. On $|z-1|=1/2$ we have $\|(zI-P)^{-1}\|\le 2\|P\|+2\|I-P\|\le6$. An expression within $1/6$ of $P$ would have a rank-one Riesz projection, by norm continuity of the projections along the straight-line path. Passing to the target-norm closure proves the estimate. For real scalars use complexification with norm $\sup_\theta\|\operatorname{Re}(e^{i\theta}z)\|$, preserving norms of real operators.
\end{proof}

We now restrict to expectations in the inner variable and identify the kernel of a singular full quotient on the algebra they generate. Write $V_0$ for the binary vector space of inner Walsh frequencies.
For a subspace $W\le V_0$ let $P_W$ be the expectation in the inner
variable with Walsh symbol $\mathbf1_W$.

The proof groups the convolution measures according to commensurability of their frequency spaces.

\begin{proposition}\label{prop:inner-expectation-algebra}
Let $\mathcal C$ be the norm-closed algebra generated by the inner expectations $P_W$, and put $\mathcal C_0=\overline{\operatorname{span}}\{P_W:\dim W<\infty\}$. For $T\in\mathcal C\setminus\mathcal C_0$ there are $U,V\in\B(E)$ with $UTV=I_E$. Every singular full quotient $\Phi$ of $\B(E)$ satisfies $\mathcal C\cap\ker\Phi=\mathcal C_0$.
\end{proposition}
\begin{proof}
Because $P_U P_W=P_{U\cap W}$, the finite linear combinations of
these expectations are dense in $\mathcal C$. Each $P_W$ is convolution by Haar probability on $W^\perp$. Convolution on $L_1$ has norm equal to the variation of its measure, by testing normalized indicators of shrinking identity cylinders and taking a weak-star limit. Outer constant tests give the same norm on $E$. Group subspaces by commensurability (their intersection has finite codimension in both). Measures from distinct classes are mutually singular: infinitely many independent additional constraints have simultaneous Haar probability zero. The completed span is thus the $\ell_1$ sum of its completed class components.

Fix a finite sum with a component of norm $d>0$ belonging to the class of an infinite $W_0$. Retain the terms for which $W\cap W_0$ has finite codimension in $W_0$. The retained sum has norm at least $d$. Choose a normalized cylinder test $u$, on a finite-dimensional frequency space $K$, detecting norm greater than $d-\varepsilon$ for this sum. Inside the intersection of the retained spaces with $W_0$, choose characters $k_0,k_1,\ldots$ linearly independent modulo $K$ and modulo each discarded $W+K$. This is possible inductively: finitely many subspaces of infinite codimension cannot cover a binary vector space. For $m$ such subspaces test on a finite-dimensional space containing $h$ independent directions modulo each, with $m2^{-h}<1$.

Insert the input on the signs indexed by $k_1,k_2,\ldots$, multiplying by $u$ and the sign indexed by $k_0$. Independence makes insertion isometric. Every resulting frequency misses each discarded space, whereas the retained terms act only on $u$. Integrating the auxiliary variables against the sign and a norming functional for the transformed $u$ gives a contractive compression to a scalar multiple of $I_E$ of modulus greater than $d-\varepsilon$. For a norm limit with a nonzero infinite-class component, the component norm persists in sufficiently accurate polynomial approximants. The same compression and Neumann inversion give the factorization. For finite-dimensional $W$, the range of $P_W$ is isomorphic to a
finite direct sum of scalar $L_p$ spaces and has SHAI. The corner lemma
therefore gives $\Phi(P_W)=0$. Continuity gives
$\mathcal C_0\subseteq\ker\Phi$, and $UTV=I_E$ gives
$\Phi(T)\ne0$ for $T\in\mathcal C\setminus\mathcal C_0$.
\end{proof}

\subsection{Identity factorizations for dyadic prefix operators}

We first consider operators that replace an initial binary word in
the outer variable. For these operators, a nonzero scalar matrix entry
can be recovered by restricting the input and output to dyadic intervals.

\begin{proposition}
Let $X\ne0$, $1\le p<\infty$, and $F=L_p(I;X)$. For $i=0,1$ define the normalized insertion and extraction on $I_i=(i/2,(i+1)/2)$ by
\[
 (S_if)(t)=
 \begin{cases}2^{1/p}f(2t-i),&t\in I_i,\\0,&t\notin I_i,\end{cases}
 \qquad
 (R_if)(t)=2^{-1/p}f\bigl((t+i)/2\bigr).
\]
For every nonzero $T$ in the norm-closed algebra generated by $S_0,S_1,R_0,R_1$, there exist $U,V\in\B(F)$ such that $UTV=I_F$.
\end{proposition}
\begin{proof}
Finite words reduce to linear combinations of prefix replacements $S_uR_v$. Restriction to scalar functions times a fixed nonzero $x\in X$ gives a faithful map into the scalar prefix algebra: vanishing on this line implies vanishing on every elementary tensor, hence on a dense subspace. Fix a non-eventually-periodic bit string and its countable orbit under prefix replacements. On $\ell_p$ of that orbit the generators act by normalized counting-measure prefix replacement. For complex scalars, Phillips's spatial uniqueness theorem
\cite[Theorem~8.7]{Phillips} identifies the two scalar spatial
representations isometrically, including at $p=1$. For real scalars restrict the complex statement, noting that complex scalar norms of real polynomials are bounded by twice their real norms.

We now pass from a scalar matrix entry to a compression on $L_p(X)$.
Choose a nonzero matrix entry $c$ of the orbit image of $T$. For a polynomial $F$ its corresponding entry $c_F$ is obtained by inserting a normalized cylinder about the input orbit point and extracting at the output point. Indeed, choose the two prefixes up to the same sufficiently late suffix of the fixed string. All terms carrying the input point to the output point agree on that cylinder; all others vanish there or miss the output cylinder. Aperiodicity excludes two distinct length changes agreeing at that point. Thus the two contractions give $UFV=c_F I$ on the entire Bochner space. This also proves the entry bound by the real norm for real polynomials. Choose $\|F-T\|<|c|/3$. Then $UTV$ is invertible by the Neumann series. Absorb its inverse into $U$.
\end{proof}

A rectangular prefix replacement can shift the remaining binary
coordinates in both variables. Majority signs on long disjoint
windows give independent coordinates with a small probability of
change under any one of the prescribed shifts.

\begin{lemma}\label{lem:majority-flips}
On the fair product of two binary sequences fix a finite initial grid,
an integer $D\ge0$ and $\delta>0$. In each sequence one can select
disjoint odd-length windows beyond the grid with the following
property. Let $c$ be the pair of sequences of their majority signs.
Then $c$ has the fair product law and is independent of the grid.
For fixed shifts $d_1,d_2$ of absolute value at most $D$, let $c'$
be the pair of majority sequences read in the shifted windows and
put $\eta=c'c$ (coordinatewise multiplication). Then $\eta$ is
independent of $c$, and $\Pr(\eta\ne1)\le2\delta$.
\end{lemma}
\begin{proof}
Enlarge each window by $D$ sites at either end, keeping all enlarged
windows disjoint within each sequence and beyond the grid. A shift
changes the sum of signs in a window by at most $2D$. For a window
of odd length $L$ a change of majority therefore requires its sum
to lie in $[-2D,2D]$. The largest binomial atom is $O(L^{-1/2})$, so we can choose the $n$th odd length $L_n$ with $\Pr(|\sum_{j=1}^{L_n}\omega_j|\le2D)\le\delta 2^{-n}$. The union bound over both sequences gives $\Pr(\eta\ne1)\le2\sum_{n\ge1}\delta 2^{-n}=2\delta$.

Reversing every sign in one enlarged window preserves the product
law. It reverses its original and shifted majorities simultaneously,
leaving their product unchanged. Thus the original majority is fair
and independent of the corresponding flip. Independence of the
enlarged windows and the grid proves the assertions for all finite
collections of windows, and hence for the two entire sequences.
\end{proof}

The majority signs allow us to compress a weighted sum of
rectangular prefix replacements to within a prescribed error of
a multiplication operator. Controlling this error gives the exact
factorization constant.

\begin{theorem}\label{weighted-prefix}
On $F=L_p(I;L_s(I))$, $1\le p,s<\infty$, let $\mathcal A$ be generated, in operator norm, by normalized prefix insertions and extractions in each variable and by all bounded measurable scalar multipliers on $I^2$. For $0\ne T\in\mathcal A$,
\[
 \inf\bigl\{\|U\|\|V\|: U,V\in\B(F),\ UTV=I_F\bigr\}=\|T\|^{-1}.
\]
Consequently $\operatorname{dist}(T,J)=\|T\|$ for every proper closed two-sided ideal $J$ of $\B(F)$.
\end{theorem}
\begin{proof}
Fix $0<\varepsilon<\|T\|/5$. Choose a finite expression $S$ in the
generators with $\|T-S\|<\varepsilon$. Moving multipliers through
partial prefix maps writes $S=\sum_jM_{a_j}S_j$, with each $S_j$ a
normalized rectangular prefix replacement. Choose finite dyadic grid
functions $f,g$ of norm one in $F$ and its conjugate mixed norm,
respectively, with $|\int gSf|>\|S\|-\varepsilon$. Indeed, after choosing $f$ by density, a fine grid expectation approximates $Sf$ and finite-dimensional duality supplies $g$. Enlarge the grid to determine all $S_j f$ and branch domains and ranges.

Set $w_j=g a_j S_j f$ and choose $\delta>0$ so that
$4\delta\sum_j\|w_j\|_\infty<\varepsilon$. Choose $D$ at least
as large as the absolute value of each change of prefix length,
and apply Lemma~\ref{lem:majority-flips} with this tolerance.
For branch $j$, its two shifts yield a flip vector $\eta_j$.
On its output rectangle, the signs read on the input are $c\eta_j$.
Extend $\eta_j$ to the whole square using the same fixed shifts.

Identify the pair of sign sequences with the original product
probability space. Define
\[
 Bu=f\,u(c),\qquad Rz=\mathbb E[gz\mid c].
\]
The product distribution of the grid and the two sign sequences
gives $\|B\|=\|f\|_F=1$. To bound $R$, condition $z$ in each
variable on its grid and signs, and write the result as
$z_0(a,\alpha,b,\beta)$, where $a,b$ are grid points and
$\alpha,\beta$ are the respective sign sequences. These two
conditional expectations are contractive in the mixed norm by
Jensen's inequality and Minkowski's inequality. Since $g$ is a
grid function, $Rz(\alpha,\beta)$ is the average of
$g(a,b)z_0(a,\alpha,b,\beta)$ over $a,b$. Thus
\[
 \|Rz(\alpha,\cdot)\|_{L_s(\beta)}
 \le \int \|g(a,\cdot)\|_{L_{s'}(b)}
           \|z_0(a,\alpha,\cdot,\cdot)\|_{L_s(b,\beta)}\,da.
\]
Here the grid measures are probability measures. H\"older's
inequality in $a$ followed by integration in $\alpha$ gives
$\|Rz\|_F\le\|g\|_{L_{p'}(L_{s'})}\|z_0\|_F\le\|z\|_F$,
with the usual supremum norms at conjugate exponent $\infty$.

Put $b(c)=\sum_j\mathbb E[w_j\mid c]$. Then
\[
 RSBu=\sum_j\mathbb E[w_j u(c\eta_j)\mid c],\qquad
 \int b=\int gSf,\qquad
 \|RSB-M_b\|\le4\delta\sum_j\|w_j\|_\infty .
\]
Indeed, the $j$th error is bounded pointwise by $\|w_j\|_\infty$
times the conditional average of
$\mathbf1_{\{\eta_j\ne1\}}(|u(c\eta_j)|+|u(c)|)$ given $c$.
By the lemma this average uses the fixed law of $\eta_j$.
Each fixed translation of the signs is an isometry on $F$, so
Minkowski's inequality bounds its norm by
$2\Pr(\eta_j\ne1)\|u\|_F\le4\delta\|u\|_F$.

For $0<k<\|b\|_\infty$, multiplication by $b$ is invertible with inverse norm at most $1/k$ on the band supported by $H=\{|b|>k\}$. This band is a contractively complemented isometric copy of $F$. In fact, with $h(t)=|H_t|$ and $A=\{h>0\}$, identify normalized Lebesgue measure on $A$ with that on $I$ and use the normalized cumulative length of $H_t$ in each inner section. The section quantiles are jointly measurable by rational sublevel tests. Multiplication by $|A|^{-1/p}h(t)^{-1/s}$ on $H$ gives the isometry, and restriction to $H$ is contractive.

Since $\|b\|_\infty\ge|\int gSf|>\|T\|-2\varepsilon$, we can take
$k=\|T\|-3\varepsilon$ in the preceding construction. Let
$J_H:F\to F$ be the isometry onto the band and let
$L_H=J_H^{-1}M_{\mathbf1_H}$ be its contractive left inverse.
Then $D_H=L_H M_b J_H$ is invertible with $\|D_H^{-1}\|\le 1/k$.
For $G=L_HRTBJ_H$ we have
\[
 \|G-D_H\|\le\|T-S\|+4\delta\sum_j\|w_j\|_\infty<2\varepsilon.
\]
Since $2\varepsilon<k$, Neumann inversion gives
$\|G^{-1}\|\le(\|T\|-5\varepsilon)^{-1}$. Taking
$U=G^{-1}L_H R$ and $V=BJ_H$ gives $UTV=I_F$. Letting
$\varepsilon\downarrow0$ yields the upper bound for the infimum,
and $\|I_F\|\le\|U\|\|T\|\|V\|$ gives the lower bound.
For a proper closed two-sided ideal $J$, the quotient identity
has norm one, so every such factorization gives
$1\le\|U\|\operatorname{dist}(T,J)\|V\|$. Taking the infimum
proves the distance formula.
\end{proof}

In particular, for a bounded unital algebra homomorphism $\Phi:\B(F)\to\B(Y)$ with $Y$ infinite dimensional, the Calkin quotient gives $\|\Phi(T)\|_{\rm ess}\ge\|T\|/\|\Phi\|^2$ for $T\in\mathcal A$. Thus $\Phi(\mathcal A)$ is closed and contains no nonzero compact operator. This applies at the inner endpoint $s=1$.

\appendix
\section{Bernoulli fibres under the generalized continuum hypothesis}
\label{sec:cardinal-extension}

Write $\Omega_\kappa=\{-1,1\}^{\kappa}$ with fair product probability,
and regard each cardinal as its initial ordinal. A subset of $\kappa$
is bounded if it is contained in an ordinal $\delta<\kappa$.

To use induction on the number of Bernoulli coordinates, we need
sets of levels whose pairwise intersections are contained in smaller
initial segments. Branches of the binary tree provide the required
sets under the generalized continuum hypothesis.

\begin{lemma}\label{lem:bounded-branches}
Assume the generalized continuum hypothesis. For each infinite cardinal $\kappa$ there is a family $(A_\alpha)_{\alpha<2^\kappa}$ of subsets of $\kappa$ such that
\[
 |A_\alpha|=\kappa,\qquad
 \sup(A_\alpha\cap A_\beta)<\kappa\quad(\alpha\ne\beta).
\]
\end{lemma}
\begin{proof}
The tree of binary strings of ordinal length less than $\kappa$ has
cardinality $\kappa$ under GCH. Index its nodes by distinct ordinals
below $\kappa$. If $\kappa$ is regular, the indices on any proper
initial segment of a branch form a bounded set, since there are fewer
than $\kappa$ of them. For singular $\kappa$, choose the indexing in
order of increasing length, well-ordering each level in its initial
cardinal order. Indeed, $\kappa$ is then a strong limit under GCH.
For every $\delta<\kappa$ the union of the levels of length at most
$\delta$ has cardinality less than $\kappa$: for infinite $\delta$
its size is at most $|\delta|\,2^{|\delta|}$. Thus the ordinal sum
of these levels has order type less than $\kappa$, as required.
Each full branch now gives $\kappa$ indices. Two different full
branches coincide only up to their first differing bit, so their
sets of indices have bounded intersection.
\end{proof}

At the first cardinal where SHAI could fail, projections onto bounded
sets of levels factor through spaces covered by the induction
hypothesis. The family in Lemma~\ref{lem:bounded-branches} then
gives $2^\kappa$ nonzero idempotents in the target that annihilate
one another.

\begin{theorem}\label{thm:bernoulli-gch}
Assume the generalized continuum hypothesis. If $\kappa$ is an infinite
cardinal, $1\le p<\infty$, and $1<s<\infty$, then
$E_\kappa=L_p((0,1);L_s(\Omega_\kappa))$ has SHAI.
\end{theorem}
\begin{proof}
For a nonempty finite $u\subset\kappa$, the Walsh character
$w_u(\omega)=\prod_{\xi\in u}\omega_\xi$ has level $\max u$.
For $A\subseteq\kappa$ let $P_A$ retain the characters of levels
in $A$ and annihilate the constant. On a cylinder polynomial the
successive level groups are the martingale differences for its
finitely many coordinates in increasing order. The scalar $L_s$
martingale transform inequality gives a bound $K_s$ for every level
multiplier with coefficients of modulus at most one \cite{HNVW}.
Density extends these operators to $L_s(\Omega_\kappa)$ and then,
pointwise in the outer variable, to $E_\kappa$.

Put $r=\max(2,s)$ and $q=\max(p,r)$. For disjoint sets of levels
$A_1,\ldots,A_m$ the cotype $r$ inequality in scalar $L_s$, applied
to $P_{A_j}g$, gives
\[
 \Big(\sum_j\|P_{A_j}g\|_s^r\Big)^{1/r}\le C_s\|g\|_s .
\]
Indeed, every signed sum of the $P_{A_j}$ has norm at most $K_s$.
For $f\in E_\kappa$ set $b_j(t)=\|P_{A_j}f(t)\|_s$.
The triangle inequality in $\ell_{q/p}$ applied to the integral of
$(b_j(t)^p)_j$, followed by the preceding estimate and $q\ge r$,
gives
\begin{equation}\label{eq:bernoulli-lower}
 \Big(\sum_j\|P_{A_j}f\|_{E_\kappa}^q\Big)^{1/q}
 \le \Big\|\Big(\sum_j b_j^q\Big)^{1/q}\Big\|_{L_p}
 \le C_s\|f\|_{E_\kappa}.
\end{equation}

Fix $p,s$ and suppose $\kappa$ is the least infinite cardinal for
which the conclusion fails. Corollary~\ref{class} settles
$\kappa=\aleph_0$. Take a noninjective surjection
$\Phi:\op(E_\kappa)\to\op(Y)$ with $Y\ne0$.
For $\delta<\kappa$, conditional expectation onto the bits below
$\delta$ has range isometric to $E_{|\delta|}$ if $\delta$ is
infinite, and to a finite sum of scalar $L_p$ spaces up to isomorphism
if $\delta$ is finite. Each range has SHAI, so the corner lemma
annihilates the expectation under $\Phi$. Since $P_A$ factors through
this expectation whenever $A\subseteq\delta$, we have $\Phi(P_A)=0$
for bounded $A$.

If $|A|=\kappa$, fix $\xi=\min A$ and a bijection from $\kappa$
onto $A\setminus\{\xi\}$. Insert a function using the relabelled
bits and multiply by $\omega_\xi$. This defines an isometry $U$ on
$E_\kappa$. Each resulting Walsh character has level in $A$,
including the image of the constant. Multiplying again by
$\omega_\xi$, averaging over unused bits, and reversing the
relabelling gives a contraction $V$ with $VP_AU=I$. Consequently
$\Phi(P_A)\ne0$.

Let $(A_\alpha)_{\alpha\in\Gamma}$ be the family from
Lemma~\ref{lem:bounded-branches}, and put $e_\alpha=\Phi(P_{A_\alpha})$.
These nonzero idempotents annihilate one another. Given disjoint
finite $F_1,\ldots,F_m\subset\Gamma$, delete from each participating
$A_\alpha$ its intersections with the other participating sets.
The deleted levels form a bounded set for each $\alpha$. The
remaining sets are disjoint, and taking their unions within each
$F_j$ gives disjoint sets $B_j$ with
$\Phi(P_{B_j})=\sum_{\alpha\in F_j}e_\alpha=:h_j$.
H\"older's inequality and \eqref{eq:bernoulli-lower} give
\[
 \Big\|\sum_j T_jP_{B_j}\Big\|
 \le C_s\big\|(\|T_j\|)_j\big\|_{\ell_{q'}}
 \qquad(T_j\in\op(E_\kappa)).
\]
Lifting target operators by the open mapping theorem gives the same
estimate for $\sum_j S_jh_j$, $S_j\in\op(Y)$, with a constant $C'$
independent of the groups. For fixed $y\in Y$ choose norming
functionals for the $h_jy$ and use them in rank-one maps to a common
unit vector, with scalar coefficients in the unit ball of $\ell_{q'}$.
Taking the supremum yields
\[
 \Big(\sum_{j=1}^m\|h_jy\|^q\Big)^{1/q}\le C'\|y\|.
\]
For any $J\subseteq\Gamma$ the net of finite subsums of
$\sum_{\alpha\in J}e_\alpha y$ is Cauchy. Otherwise one could
choose successively disjoint finite groups in $J$ whose sums have
norm bounded below by a fixed positive number, contradicting the
last inequality. The case $m=1$ bounds the limit operator uniformly.
Write $Q_Jy=\sum_{\alpha\in J}e_\alpha y$. Since $Q_Je_\alpha=\one_J(\alpha)e_\alpha$ and $e_\alpha\ne0$, the map $J\mapsto Q_J$ is injective. Cylinder simple functions give $\operatorname{dens}E_\kappa\le\kappa$, hence $|E_\kappa|\le\kappa^{\aleph_0}$. Surjectivity would therefore imply
\[
 2^{2^\kappa}\le|\op(Y)|\le|\op(E_\kappa)|
 \le(\kappa^{\aleph_0})^\kappa=2^\kappa ,
\]
a contradiction.
\end{proof}

\end{document}